\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\providecommand{\paragraph}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\bbQ}{\mathbb Q}

\allowdisplaybreaks[1]
\tikzset{base/.style={rectangle,rounded corners=2pt,draw=black!70,align=center,minimum height=12mm,text width=40mm,inner sep=2pt,font=\footnotesize},
ext/.style={base,dashed,draw=citeblue,fill=citeblue!3},
main/.style={base,fill=black!7,line width=0.9pt},
arr/.style={-{Stealth[length=1.6mm]},semithick,draw=black!75}}

\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\OO}{\mathcal O}

\newcommand{\dd}{\mathrm d}
\newcommand{\ct}{\operatorname{CT}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\calD}{\mathcal D}

\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Proj}{\operatorname{Proj}}

\newcommand{\one}{\mathbf1}
\title[Transportation charts for hypergeometric systems]{Transportation polytopes, weighted configurations and the toric covering problem for $E(n,m)$}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\date{28 December 2026. Research manuscript (R10)}
\begin{document}
\begin{abstract}
We construct a Zariski atlas of weighted Grassmannian torus quotients by
opens of projective toric varieties of transportation polytopes. The classical
partial gauge for $E(n,m)$ becomes a compatible system of GKZ presentations
on this atlas. We distinguish equations in homogeneous coordinates, twisted
descent and middle extension on the coarse quotient. A wall criterion
characterizes local scalar normalizations at all closed orbits.
For $m=2n$ the charts can be taken from a single Birkhoff polytope.
A directed cut estimate gives a small resolution for arbitrary interior
rational weights. We compute the local Betti numbers by a sum over trees.
Invariant reduction yields a global cyclic module, and one explicit
family of walls detects failure of the normalized map to operators
on the coarse ring. We apply the atlas to periods of graphs of pencils.
We classify uniqueness of logarithm-free solutions at smooth refinements of secondary
corners by a common matching and compute the top logarithm along positive
arcs. For any realizable matroid, all pivots recover the normalized
secondary closure. Sparse quivers exhibit sharp failures of smallness.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction and results}
Hosono, Lian, Takagi and Yau \cite[Theorem~7.1 and Conjecture~7.4]{HLTY}
give a covering of the compact parameter space of $E(3,6)$ and ask for
a Zariski covering by toric opens with local GKZ presentations for $E(n,m)$.
A single minor chart suffices to treat configurations in general position.
The global question is how the charts reach the strictly semistable
boundary and how one interprets the differential equations there.

Fix $1\le n<m$, put $k=m-n$, and work over $\CC$. Let
\[
 G=\Gr(n,m),\quad T=(\CC^*)^m/\CC^*,\qquad
 0<w_j<1,\quad w_j\in\bbQ,\quad\sum_j w_j=n .
\]
Use column scaling and the weighted quotient $M_w=G/\!/_{w}T$
of Section~\ref{git}. We allow arbitrary complex exponents
$-\lambda_j$ with $\sum\lambda_j=n$. The vector $w$ specifies the
compactification and $\lambda$ specifies the equations. Write
$w(S)=\sum_{j\in S}w_j$, and similarly for other vectors.

\begin{introtheorem}[The covering]\label{A}
For each $n$-subset $I$ of the column labels there is an open in
the projective toric variety of the transportation polytope with margins
\[
 (1-w_i)_{i\in I},\qquad (w_j)_{j\notin I},
\]
isomorphic to an open in $M_w$. These opens cover $M_w$ including all
strictly semistable classes. In homogeneous coordinates the full system
on each open is the GKZ module for the complete bipartite graph
$K_{n,k}$ with row parameters $\lambda_i-1$ and column parameters
$-\lambda_j$, with the determinant factor of the frame removed.
The identifications are identities of localized differential modules
for all exponents. For $m=2n$ and equal weights the covering can be
chosen to have $\frac{1}{n+1}\binom{2n}n$ charts of the form
$\det Z\ne0$ on the Birkhoff toric variety.
\end{introtheorem}

The determinant condition uses homogeneous matrix coordinates.
The overlap of two charts can involve a nonmonomial determinant.

\begin{introtheorem}[Normalization and descent]\label{B}
A regular logarithmic scalar gauge cancelling the infinitesimal
frame and torus weights exists locally above every point of $M_w$
if and only if
\begin{equation}\label{wall}
 \lambda(S)=w(S)\qquad\text{whenever }w(S)\in\ZZ .
\end{equation}
The gauges can then be taken to be complex powers
of invertible Pl\"ucker factors. Their transition connections descend
to the coarse opens. The descended systems on the stable quotient
and their regular holonomic middle extensions on $M_w$ are locally
the corresponding reductions and middle extensions of the GKZ systems.
For $w$ off the walls every $\lambda$ is allowed. On any
wall $\lambda=w$ is allowed.
\end{introtheorem}

\begin{introtheorem}[A small perturbation]\label{C}
Put $\bar w=(n/m,\ldots,n/m)$ and take a generic rational vector
$v$ of sum zero. For all sufficiently small positive rational $\delta$
the variation of quotient
\[
 M_{w+\delta(w-\bar w)+\delta^2 v}\longrightarrow M_w
\]
is a projective small resolution in the intersection-cohomology sense.
For $w=\bar w$ it is crepant.
\end{introtheorem}

\begin{introtheorem}[Invariant reduction]\label{D}
For all $w,\lambda$ as above there is a global filtered algebra on
$M_w$ with a cyclic module given locally by invariant reduction of
the full homogeneous GKZ presentation. Suppose \eqref{wall} holds.
After the regular scalar gauges of Theorem~\ref{B}, the natural
restriction of the reduced algebra to differential operators on
the coarse rings is locally an isomorphism everywhere if and only if
\[
             w(S)\ne1\quad\text{for every }S\text{ with }|S|=m-n .
\]
For equal weights the only exceptional pair is $(n,m)=(2,4)$.
\end{introtheorem}

Corollaries~\ref{semi} and~\ref{gor} give sharp tests for
semismallness and the Gorenstein property. In particular the
exceptional slices of Theorem~\ref{D} are smooth. This explains
why smoothness alone is too weak a test for descent of operators.

\begin{introtheorem}[Boundary data]\label{E}
For $n,k\ge2$ and $0<\lambda_i<1$, a full-dimensional smooth refinement corner
of a pivot secondary fan has just one logarithm-free solution line
exactly when every maximal simplex contains a fixed perfect matching
of complementary exponents. For half exponents, generic positive arcs with a unique
minimum matching have maximal nilpotency in middle sign cohomology.
On any matroid realization locus the normalized simultaneous pivot
closure agrees with the normalized secondary closure of
Corollary~\ref{closure}.
\end{introtheorem}
Theorem~\ref{matching} and Proposition~\ref{triangles} give the test.
The matching corners have $(n-1)^2$ independent monodromy logarithms in
the half-exponent case by Corollary~\ref{independence}, and
Proposition~\ref{cornerlift} locates them on the global closure.
Before smooth refinement, Theorem~\ref{countmatches} gives $15$
such labelled points for six lines and $6510$ for eight planes.
A separate integer computation gives $3\,083\,249\,610$ for ten
hyperplanes.
The first assertion of Theorem~\ref{E} concerns the full system, the second a geometric
period as in Theorem~\ref{leading}, and the third the entire family
of pivots. Section~\ref{quiver} gives independent tests for arbitrary
strongly connected quivers with scalar vertex spaces.
Section~\ref{relations} extends the operator and fibre tests to
normal toric presentations with relations, and computes the
weighted GIT image of every pivot secondary corner.
Corollary~\ref{avoid} shows that the full secondary morphism
cannot be semismall when both sides of the transportation array
have size at least four.

\paragraph{Scope.}
Theorem~\ref{A} answers the covering question of \cite[Conjecture~7.4]{HLTY}
in homogeneous GKZ coordinates on the GIT parameter space.
Theorem~\ref{B} gives a precise coarse interpretation including
the double-cover parameters. Local reduction permits removing Euler
factors. A global scalar trivialization of all fractional powers is a
stronger requirement. At a singular quotient point the choice of extension
matters. We specify that choice, give an additional invariant-operator
formulation in Sections~\ref{radial} and~\ref{global}, and do not identify different
extension functors. We make no assertion that all secondary fans glue
or that all large complex structure limits are known.

\section{Proof strategy and priority}
\begin{center}
\begin{tikzpicture}
\node[ext] (p) at (-4.95,0) {Pl\"ucker monomials\\and torus GIT};
\node[ext] (r) at (0,0) {Classical partial\\gauge \cite{GGR}};
\node[ext] (v) at (4.95,0) {Variation of quotient\\and quivers \cite{Rei}};
\node[base] (t) at (-4.95,-2) {Transportation\\charts};
\node[base] (g) at (0,-2) {Equality of\\localized ideals};
\node[base] (f) at (4.95,-2) {Support blocks and\\directed cuts};
\node[main] (a) at (-4.95,-4) {Theorem~\ref{A}\\toric atlas};
\node[main] (b) at (0,-4) {Theorem~\ref{B}\\scalar gauges};
\node[main] (c) at (4.95,-4) {Theorem~\ref{C}\\small resolution};
\node[ext] (m) at (-4.95,-6) {Torus operators\\\cite{Mus,MV}};
\node[main] (d) at (0,-6) {Theorem~\ref{D}\\invariant reduction};
\node[base] (q) at (4.95,-6) {Arrow slices\\and tree counts};
\foreach \u/\v in {p/t,r/g,v/f,t/a,g/a,g/b,f/c,a/b,b/d,m/d,c/q,q/d} \draw[arr] (\u)--(\v);
\end{tikzpicture}
\end{center}
Dashed nodes denote prior methods. Gel'fand, Graev and Retakh
\cite[\S7, Proposition~2, (7.16)--(7.19), Theorem~1]{GGR} already identify the
reduced equations and their lattice. In their equation (7.18)
substitute $\alpha_j=-\lambda_j$ and replace their pair of
dimensions by $(n,m)$ to obtain exactly \eqref{H}.
This classical reduction is
also explicit in \cite[\S3]{HLTY}. The question addressed by the
first two theorems is compatibility on a covering of weighted compact
quotients, with a test at closed orbits for cancelling the Euler weights.
The six-line case of Theorem~\ref{A} is already covered
by \cite{HLTY}. Transportation polytopes, the Grassmannian correspondence
with configurations, and the relation between matroid polytopes and
torus orbits are classical \cite{CLS,Kap,GGMS}.

Reineke \cite[Theorem~4.3 and \S6.2]{Rei} treats small resolutions for
quiver moduli with the specified symmetry of the Euler form, including
equal-weight configurations. Our argument gives a direction of
perturbation and a fibre estimate also when the off-diagonal
multiplicities in the local quiver are unequal. Section~\ref{graph}
explains which sparse cyclic configurations enter the stable
space and gives a criterion for configurations on more general graphs.

The operator calculation draws on the torus methods of
\cite{Mus,MV}. The point of Theorem~\ref{D} is the test on the
original configuration weights for this particular quotient
presentation. The same local arrows control this test and the
tree calculation in Section~\ref{betti}.

\subsection{Which statement is being proved?}\label{meaning}
In \cite[\S7]{HLTY} the model is Theorem~7.1. Its local system of
equations is specified by Proposition~3.1 of that paper in nine
homogeneous variables, with Euler equations. The underlying open in
the quotient has dimension four. Thus the statement has two layers.
One must cover the parameter space itself, then compare the systems
with the Euler equations included. Counting coordinates before the
quotient as independent moduli would already give the wrong dimension
for six lines. Here is the precise correspondence.
\begin{enumerate}
\item On the Grassmannian use the ordinary minor cells. On the compact
GIT parameter space use the saturated opens of Lemma~\ref{chart}.
On either space the local homogeneous equations, as cyclic modules,
are those of Proposition~\ref{cancel}. This proves the covering
assertion in \cite[Conjecture~7.4]{HLTY} with the homogeneous convention
of its six-line example. It applies in particular to the equal-weight
compactification for every $n,m$.
\item For an actual object on the quotient one has to specify a
category. Section~\ref{global} constructs the invariant reduction with
its operator algebra at every parameter. Section~\ref{descent} explains
the regular-gauge and intermediate-extension conventions. They answer
further questions left unspecified by the covering statement.
\item The discussion following the conjecture in \cite{HLTY} also
raises the geometry of secondary fans and the analogue of their
Theorem~7.2 on large complex structure limits. No such conclusion
follows from an isomorphism of local equations alone. For instance
the determinant change of basis in \eqref{pivot} need not preserve
a torus boundary. Sections~\ref{corners} and~\ref{fans}
supply additional arguments for specific limits. They recover
the unrefined matching points in the six-line case and give
a labelled count for eight planes. The smooth refinement
used in the logarithm test is local. No comparison of all
global resolutions or all mirror maps is implicit.
\end{enumerate}
The same distinction matters for the motivating trinomial series.
The ambient parameter space controls changes of frame. The sparse
families in Section~\ref{graph} impose extra conditions on those
frames. A further geometric operation selects the part of cohomology
used for periods. Identifying that part, or showing that it has
additional endomorphisms on a special locus, requires additional
input.

\section{GIT and transportation charts}\label{git}
Write $p_I$ for the maximal minors of an $n\times m$ matrix $A$ of
rank $n$, with labels ordered increasingly inside each minor.
The Pl\"ucker ring $R=\CC[p_I]$ has both the usual grading by number
of factors and the multigrading $\deg p_I=\one_I$. Choose a positive
integer $L$ clearing the denominators of $w$. In this notation
\[
 M_w=\Proj\bigoplus_{h\ge0} R_{hL,hLw}.
\]
Changing $L$ has no effect, by the Veronese construction. We recall
some details to control the opens at nonfree orbits. A matrix is
semistable precisely when a monomial $s=\prod p_B^{u_B}$ of positive
degree $l$ divisible by $L$ and multidegree $lw$ is nonzero on it.
Indeed the weight space is spanned by these monomials, as the
relations are homogeneous in both gradings. Equivalently $w$ belongs
to the convex hull of $\one_B$ for nonzero $p_B$. This is the base
polytope of the column matroid, given by
\begin{equation}\label{ineq}
 x([m])=n,\quad x_j\ge0,\qquad x(S)\le\rk A_S\quad(S\subset[m]).
\end{equation}
For completeness maximize any linear functional by ordering the
coefficients decreasingly and taking successive independent columns.
The chosen basis achieves equality for each prefix. Summation by parts
shows it attains the upper bound from \eqref{ineq}, proving the
description by separation. Stability means that $w$ is in the full
interior relative to the hyperplane $x([m])=n$, by the torus numerical
criterion \cite{MFK}. Here it is equivalent to strict inequalities
for all nonempty proper $S$ in the rank test.

Suppose $p_I$ occurs in $s$. On the cell $p_I\ne0$ write the columns
in order $I,I^c$, so
\[
 A=B[I_n\mid Z],\qquad B=A_I,\qquad Z=B^{-1}A_{I^c}.
\]
The notation for $p_J([I_n\mid Z])$ always uses the original labelled
columns. Put $f_{I,s}(Z)=s([I_n\mid Z])$, a signed product of
square minors of $Z$, possibly including minors of size zero.
Under $T$ one has $z_{ij}\mapsto t_i^{-1}t_j z_{ij}$.
Writing $\theta_I=w-\one_I$, the polynomial $f_{I,s}$ has
weight $l\theta_I$ since
\begin{equation}\label{factor}
 s(A)=\det(B)^l f_{I,s}(Z).
\end{equation}
Define the projective toric variety
\[
 Y_I=\Proj\bigoplus_{h\ge0}\CC[Z]_{hL\theta_I}.
\]
The monomials of degree $h$ have exponent arrays with the margins
of Theorem~\ref{A} multiplied by $hL$. This identifies the graded
semigroup with all lattice points of the cone over the scaled
transportation polytope. In particular it is saturated. The
positive margins have equal total and the product of the two margin
vectors divided by that total is a strictly positive feasible array.

\begin{lemma}\label{chart}
There is a natural isomorphism
$D_+(s)\simeq D_+(f_{I,s})\subset Y_I$. For fixed $I$ the
isomorphisms glue as $s$ varies through monomials containing $p_I$.
\end{lemma}
\begin{proof}
The locus of $s\ne0$ on $G$ is wholly in the chosen cell, where it
is $f_{I,s}\ne0$. The quotient on this open is affine with ring
$\CC[Z,f_{I,s}^{-1}]^T$. Indeed the degree-zero homogeneous fractions
on $G$ are the regular functions there, and taking invariants selects
numerators of multidegree equal to that of the denominator. On the
toric side a fraction $g/f_{I,s}^h$ is invariant precisely if $g$
has weight $hl\theta_I$, giving the same ring. These identifications
agree on the common localization given by $ss'$, proving the gluing.
\end{proof}

Every $D_+(s)$ occurs for at least one $I$. Also, the opens are
saturated on both sides. Closed orbits and stabilizers on the
semistable opens agree under the cell description. If the chart
changes from $I$ to $J$, write $U=[I_n\mid Z]$ with its original
labels, $P=U_J$. On the overlap the maps are
\begin{equation}\label{pivot}
 B'=BP,\qquad Z'=P^{-1}U_{J^c}.
\end{equation}
These changes commute with column scaling followed by the new
normalization. Matrix multiplication proves the cocycle identity,
including determinant signs.

\subsection{The balanced case}
Suppose $m=2n$, $w_i=1/2$ and $L=2$. We claim that complementary
products $p_Ip_{I^c}$ suffice. Here is an argument avoiding any
assumption that they generate the invariant ring. Semistability gives
$|S|\le 2\rk A_S$. The polynomial
\[
 \det\begin{pmatrix} A\\ A\operatorname{diag}(t_1,\ldots,t_{2n})
       \end{pmatrix}
\]
is nonzero exactly when the columns partition into two bases by
Laplace expansion. To see nonvanishing, for each column $a_j$ use
the subspace $V_j=\langle(a_j,0),(0,a_j)\rangle$. The dimension of
any sum over $S$ is $2\rk A_S\ge |S|$. These inequalities give
independent representatives. Indeed, induct on the number of spaces.
If a nonempty proper subset is tight, solve there and in the quotient
by its sum. Otherwise choose one nonzero vector in the first space
and pass to its quotient, losing at most one dimension in every
remaining inequality. The single-space case is immediate. Generic
representatives are therefore independent and can be scaled to
$(a_j,t_j a_j)$, proving the claim.

By standard monomial theory for the Grassmannian \cite{Ful}, the
multidegree $(1,\ldots,1)$ part in Pl\"ucker degree two has a basis of
standard tableaux with two columns of height $n$. Explicitly
$I=(i_1,\ldots,i_n)$, $I^c=(j_1,\ldots,j_n)$ are increasing and
$i_a<j_a$ for each $a$. Thus these products still cover.
Their number is the Catalan number by the ballot reflection rule.
On each such chart the margins after scaling equal one and
$f_{I,s}=\det Z$ up to sign. This gives five opens for $E(3,6)$
and fourteen for $E(4,8)$. We do not claim minimality.

\section{Differential modules on the charts}\label{equations}
On the space of full frames take the cyclic left differential
module with generator $e$ subject to the equations
\begin{align*}
 (L_{ri}+\delta_{ri})e&=0,&
 L_{ri}&=\sum_j a_{ij}\partial_{rj},\\
 \left(\sum_r a_{rj}\partial_{rj}+\lambda_j\right)e&=0,&
 D_{rs}^{jh}e&=(\partial_{rj}\partial_{sh}-\partial_{sj}\partial_{rh})e=0 .
\end{align*}
Here $\partial_{rj}=\partial/\partial a_{rj}$. The sum condition on
$\lambda$ ensures compatibility of the traces. This is the frame
presentation of $E(n,m)$. For fixed $I$ let $\mathcal H_I$ on
$\Mat_{n,k}$ have generator $v_I$ with
\begin{equation}\label{H}
 \sum_{j\notin I} z_{ij}\partial^Z_{ij}v_I=(\lambda_i-1)v_I,\qquad
 \sum_{i\in I} z_{ij}\partial^Z_{ij}v_I=-\lambda_j v_I,
\end{equation}
and all two by two minors of the matrix of $Z$-derivatives zero.
This is the GKZ presentation for columns $(e_i,e_j)$ in the two
blocks. In fact two derivative monomials of the same margins differ
modulo the quadratic exchanges by zero. List the slots in fixed
row order and permute the assigned column labels by transpositions.
Each transposition is either trivial or a quadratic exchange.

\begin{proposition}\label{cancel}
On $p_I\ne0$ the frame module equals the exterior product of the
trivial connection on $\mathrm{GL}_n$ and $\mathcal H_I$, with
$e=\det(B)^{-1}v_I$.
\end{proposition}
\begin{proof}
In the localized Weyl algebra one has
\[
 \sum_j a_{ij}D_{rs}^{jh}=
 \partial_{sh}(L_{ri}+\delta_{ri})-
 \partial_{rh}(L_{si}+\delta_{si}).
\]
The constants here are essential. Modulo the row equations it suffices
to keep boxes with $j,h\notin I$. First fix $h\notin I$ and solve for
the missing boxes using $B^{-1}$. Then use antisymmetry in the column
indices and repeat for $h\in I$. This is left-ideal elimination with
regular coefficients on the whole cell.

The vector fields $L_{ri}$ act on $B$ by left infinitesimal
multiplication and kill $Z$. Their equations make $v_I=\det(B)e$
horizontal in the $B$ directions, which they span. For $j\notin I$
the column derivative vector is $B^{-t}\partial^Z_{\cdot j}$.
It differentiates no entry of $B^{-1}$, so the remaining minors
transform by the invertible exterior square of $B^{-t}$.
The Euler operator of a pivot column scales the corresponding
column of $B$ and inversely scales the corresponding row of $Z$.
The factor $\det(B)^{-1}$ contributes $-1$. The other columns scale
only themselves in $Z$. This proves \eqref{H} in both directions.
\end{proof}

On overlaps the horizontal generators satisfy $v_J=\det(P)v_I$
in the coordinates \eqref{pivot}. This follows from their definition
and holds as a differential module identity even along vanishing
nonpivot minors. Together with Lemma~\ref{chart} this proves
Theorem~\ref{A}. In particular, before the torus quotient there
is an ordinary differential module on the whole Grassmannian.
No choice of a solution basis or genericity of the exponents is involved.

The generic rank is $\binom{m-2}{n-1}$. Indeed changing signs on the
first block gives a graph incidence matrix. After deleting a dependent
row it is totally unimodular, by expansion on a column with at most
one nonzero entry or by a row dependence. This makes the semigroup
normal by taking integral vertices of nonnegative fibres. Its ring
is Cohen--Macaulay by \cite{Hoc}, so the normalized volume computes
the rank throughout parameter space in the sense of varying the Euler
parameter \cite{MMW}. The polytope here is the product of simplices
$\Delta_{n-1}\times\Delta_{k-1}$, giving the stated binomial coefficient.
Its dimension and role differ from those of the transportation
polytope parametrizing the quotient.

\subsection{The five six-line charts in the original coordinates}
It is useful to compare every normalization in one example.
In the balanced case every integral array of common margin $h>0$
is a sum of $h$ permutation arrays. In fact the neighbours of any
set of rows $S$ have capacity at least $h|S|$ and hence cardinality
at least $|S|$. This gives a perfect matching by the independent
representatives argument above applied to the spans of the coordinate
vectors of the neighbours. Expand the determinant of the independent
representatives to find the matching, subtract it and repeat.
For $n=3$ order the six permutation monomials $X_0,\ldots,X_5$
with even permutations first. Their only generating relation is
\[
 X_0 X_1 X_2=X_3 X_4 X_5 .
\]
Indeed both products contain each matrix entry once. The cone has
dimension $(3-1)^2+1=5$ by the independent margin conditions and
its strictly positive point. The displayed relation generates the
prime kernel of height one since the binomial is primitive and linear
in $X_0$. The chart deletes the hyperplane
$X_0+X_1+X_2-X_3-X_4-X_5=0$, which is precisely $D_0$ of
\cite[(6.1)]{HLTY} up to the permutation labels.

Write $R_i,C_j$ for the row and column Euler operators in \eqref{H}.
In the convention of \cite[(2.7)--(2.9)]{HLTY}, set
\[
 Z=\begin{pmatrix}a_2&b_1&c_0\\a_0&b_2&c_1\\a_1&b_0&c_2\end{pmatrix}.
\]
Take $C_a,C_b,C_c,R_2-C_a,R_3-C_b$ as the five operators. Their
parameters are $(-1/2,-1/2,-1/2,0,0)$ at half weights. In variable
order $a_0,a_1,a_2,b_0,b_1,b_2,c_0,c_1,c_2$ the last two rows are
\[
 (0,-1,-1,0,0,1,0,1,0),\qquad (0,1,0,0,-1,-1,0,0,1).
\]
The first three are the indicators of the three consecutive triples.
The change is integral and reversible since $\sum R_i=\sum C_j$.
It preserves the box lattice exactly. This recovers the GKZ data of
\cite[Proposition~3.1]{HLTY} and explains why their five charts and
our five charts have the same local model. The same construction for
$E(4,8)$ uses sixteen entries, seven independent Euler operators,
nine quotient parameters and fourteen opens. A change in $n$
alters the projective toric variety and its singularities.

\section{Descent at stabilizers}\label{descent}
We give precise conventions for Theorem~\ref{B}. In a frame chart
a logarithmic scalar gauge is multiplication of scalar solutions by
a formal product of powers of units. Equivalently tensor the cyclic
module by the line with generator $b$ and
$\partial b=(\sum c_i\,\partial\log u_i)b$, for units $u_i$
and constants $c_i$ in $\CC$. This prescription has regular
coefficients on the chart and requires no single-valued power function.
The sign convention gives the product of solutions because solutions
are Hom into functions. To cancel the frame and column weights, the
one-form of the gauge must evaluate to
\[
 \operatorname{tr}H+\sum_j\lambda_j t_j
\]
on the infinitesimal action of $(H,\operatorname{diag}(t_j))$
by left multiplication and right scaling. Necessity in the theorem
holds even for an arbitrary regular one-form with those contractions.

\begin{proof}[Proof of Theorem~\ref{B}]
If $\emptyset\ne S\subsetneq[m]$ and $w(S)=a\in\ZZ$, then
$1\le a<n$. Use two independent blocks of ranks $a,n-a$ on $S,S^c$
with all maximal minors within each block nonzero. By \eqref{ineq}
this is semistable. The infinitesimal column scaling by one on $S$
and zero elsewhere is cancelled on this frame by the negative
identity on the first block. A regular one-form evaluates to zero
on a vanishing vector field at this point. Hence $\lambda(S)=a$.

Conversely, take any semistable frame. In its base polytope let
$F$ be the minimal face containing $w$. By \eqref{ineq}, the affine
span of $F$ is cut out by the total equation and the active rank
equalities. Positivity excludes active coordinate lower bounds.
Condition \eqref{wall} puts $\lambda$ in the complex affine span of
$F$. Write
\[
 \lambda=\sum_{B\in\mathcal B}c_B\one_B,\qquad
 \sum_B c_B=1 ,
\]
where $\mathcal B$ indexes the vertices of $F$. As $w$ lies in its
relative interior it is a strictly positive rational convex
combination of all these vertices. For instance first subtract
a small rational multiple of their average and renormalize inside
the face. Clearing denominators gives a monomial $s$ as in
Section~\ref{git}, nonzero here, with support exactly $\mathcal B$.
On the entire inverse image of $D_+(s)$ use
\[
 \omega_s=\sum_{B\in\mathcal B} c_B\,\dd\log p_B .
\]
The contraction property follows from the determinant character
and the displayed expression for $\lambda$. If $\lambda=w$, this
can simply be $\dd\log s/l$. For a pivot $I$ in the support the
frame part is $\dd\log\det(A_I)$, and the remaining part uses
only minors of the normalized matrix. Thus the same gauge is
obtained from the homogeneous GKZ presentation.

On overlaps the difference of two coefficient vectors, completed by
zeros, belongs to the kernel of the integer matrix of basis indicators.
This kernel over $\CC$ is spanned by integer relations $u$. Each
$\prod p_B^{u_B}$ is invariant under the frame and column actions,
has degree zero and is a unit over the overlap. By the invariant-ring
description of Lemma~\ref{chart} it descends to a unit downstairs.
Thus the difference of the gauges is a sum of logarithmic differentials
of units on the coarse overlap. These transition forms compose
additively. One can either read this on the common dense smooth locus
or use the lattice of relations directly. In the latter description
integral relations multiply as units on the entire overlap. For
local systems the corresponding Kummer characters are obtained
by taking the exponential of the weighted winding numbers of these
units. Their cocycle holds even at singular points.

We spell out the descent. A stable orbit has connected support graph in
the matrix chart. Its vertices are the $n$ pivot rows and $k$ remaining
columns and its edges are the nonzero entries. Indeed the stabilizer
consists of vertex scalings constant on each component, modulo one
common scalar. On a spanning tree of nonzero entries one can set
every entry equal to one by a unique element of $T$, regularly in
the entries. These invariant opens on the stable set give actual
product charts for the geometric quotient. In each chart the gauged
cyclic generator is killed by all vertical Euler operators.
The resulting module is the pullback of a module on the section.
For an algebraic verification, write the chart as $T\times U$ and
use Laurent coordinates on $T$. Modulo the vertical Euler equations
a relation on the generator is a finite sum
$\sum t^u P_u$ with $P_u\in\calD_U$. Applying polynomials in the
vertical Euler operators separates its summands, since their
weights are distinct. Dividing by $t^u$ gives exactly the relations
on $U$. This also proves independence of the tree. Changes between
the scalar gauges tensor by the transition connections just described.

The original GKZ modules are regular holonomic by homogeneity
\cite{Hotta}. The logarithmic factors have regular singularities,
and regular holonomicity survives these local product reductions.
For a stable open inclusion $j$ into each coarse chart we take
the image of the perverse degree-zero comparison from $j_!$ to
$Rj_*$ on the perverse de Rham complex. This is the intermediate
extension \cite{BBD}. On a singular variety one may equivalently
use regular holonomic modules in local smooth embeddings supported
on the variety, by Kashiwara equivalence and Riemann--Hilbert
\cite{HTT}. Tensoring by the transition local systems is exact and
commutes with this image since they extend across the overlap.
This proves the claimed twisted comparison on the full quotient.
One may instead take the middle extension directly from the
general-position locus, provided one uses this convention on both
sides.
\end{proof}

\paragraph{Two distinct choices.}
On a generic compactification the wall test is empty except for the
total relation. On the equal-weight quotient with $m=2n$ and $n\ge2$
it requires $\lambda_i+\lambda_j=1$ for all distinct labels,
hence $\lambda_i=1/2$. For example
$(1/3,1/3,2/3,2/3)$ fails on the equal-weight four-point quotient
at the split $12\mid34$. The homogeneous GKZ presentation still holds.
A singular connection allowed to have poles through that orbit would
not meet the regular-gauge requirement.

For an ordinary global object one can also choose a single scalar
normalization on the general-position locus. All minors there are
units and the uniform matroid has full-dimensional base polytope,
so the construction works for every $\lambda$. Its middle extension
is an ordinary regular holonomic object on $M_w$. The toric charts
compute this same extension from the same dense normalization.
The gauge in this construction may have poles on the boundary.
This is different from requiring regular local gauges over every
semistable orbit.

\section{Differential operators on the balanced quotient}\label{radial}
In the double-cover case we give an additional local description on the
singular affine rings themselves. This also explains a restriction in
using operators on a coarse quotient. Write $D(R)$ for the ring of
algebraic differential operators on a commutative algebra $R$ defined by
iterated commutators. This convention for operators on a singular ring
is distinct from the smooth-embedding convention for perverse sheaves.
The calculation is an instance of toric differential-operator
methods as in Musson \cite{Mus}. We give it directly for the
particular presentation required here.

Take $m=2n$, $n\ge3$ and a chart of Section~\ref{git} with
$\det Z\ne0$. Some permutation product is nonzero, so reorder the
nonpivot labels to put that product on the diagonal. Inverting it
and dividing each column by its diagonal entry gives a matrix $I_n+X$
with zero diagonal in $X$. The residual torus acts by
$x_{ij}\mapsto (t_j/t_i)x_{ij}$ for $i\ne j$.
Let $E$ be the directed edges of the complete graph without loops,
$A_0$ its incidence matrix, $L_0=\ker_{\ZZ}A_0$ and
\[
 R_0=\CC[L_0\cap\mathbb N^E],\qquad
 \Delta=\det(I_n+X)\in R_0 .
\]
Here $\mathbb N$ includes zero. This open in $M_w$ has ring
$R_0[\Delta^{-1}]$. Indeed in $Y_I$ use the degree-one permutation
monomial open, then invert the ratio of determinant to monomial.
The character remaining after the diagonal normalization is zero
on the residual torus, since opposite half-weights in each diagonal
pair cancel. The regular determinant gauge for the full
normalization includes the factor with differential
$\frac12\dd\log\Delta$.

\begin{proposition}\label{rad}
For $n\ge3$ restriction to invariant polynomials induces an isomorphism
\[
 \frac{D(\CC[X])^T}{\langle A_0\vartheta\rangle}
       \ \simeq\ D(R_0),\qquad \vartheta_e=x_e\partial_{x_e}.
\]
Here $T$ denotes the residual torus, and the same assertion holds
after inverting $\Delta$.
\end{proposition}
\begin{proof}
In the Laurent ring every operator is a finite sum
$x^u P(\vartheta)$. Preserving the polynomial ring requires the
coefficient for $u$ to be divisible by
\[
 F_u(\vartheta)=\prod_{u_e<0}\ \prod_{j=0}^{-u_e-1}(\vartheta_e-j).
\]
Indeed these are precisely the missing exponents, and vanishing on
each integer grid of that form implies divisibility by its linear
factor. Every such product gives a polynomial differential operator
by replacing falling factorials with ordinary derivatives.
The invariants select $u\in L_0$. Modding out by the Euler equations
restricts $P$ to $L_0\otimes\CC$ in the free summand
$x^u F_u\CC[\vartheta]$. No coordinate form vanishes identically
on this subspace.

Conversely the group generated by the nonnegative circulations is
$L_0$, by adding a large multiple of the all-ones circulation.
Differential operators localize to the group algebra, so every
operator of $R_0$ has a Laurent expansion there with coefficient
polynomials on $L_0\otimes\CC$. For each edge $e$, there is an
integral circulation positive on every other edge and zero on $e$.
Each other directed edge lies on a cycle avoiding $e$, using a
third vertex if necessary. Sum such cycles. These positive points
show that the nonnegative circulations on that facet span its full
hyperplane, and distinct edges give distinct hyperplanes. An
integral cycle with value one at $e$ gives translates with value $j$
for each $j\ge0$. Thus the allowed nonnegative lattice points with
coordinate $j$ are Zariski dense in the corresponding hyperplane.
The identical divisibility test now gives precisely the restrictions
of $F_u$. This proves both surjectivity and injectivity.
Localization at the invariant element $\Delta$ preserves the calculation
by localization of differential operators on finitely generated
algebras in characteristic zero and clearing invariant denominators.
\end{proof}

Consequently the residual invariant module of the normalized matrix
system is a cyclic module over the ordinary ring $D(R_0[\Delta^{-1}])$.
Indeed the vertical Euler operators annihilate its invariant part
and taking weight zero is exact on the equivariant presentation.
The induced annihilator is obtained by taking the weight-zero part
of the full normalized left ideal and applying Proposition~\ref{rad}.
This procedure retains invariant multiples of nonzero-weight equations.
In particular one cannot simply discard every noninvariant generator.
The result gives an operator presentation with no choice of a tree
through a strictly semistable orbit. We have made no identification
of this invariant module with an arbitrary sheaf-theoretic extension.

The inequality $n\ge3$ is necessary here. For $n=2$ the two-cycle
has invariant ring $\CC[x_{12}x_{21}]=\CC[u]$. In degree $-1$ the
falling factorial upstairs restricts to $\vartheta_u^2$, missing
$u^{-1}\vartheta_u=\partial_u$. The two coordinate hyperplanes
have become one.

\section{Weighted small resolutions and a sharp chamber test}\label{small}

Here we refine Theorem~\ref{C}. For every proper nonempty $S$ with
$w(S)$ integral write
\[
 d(S)=m w(S)-n|S|.
\]
Let $w'$ be sufficiently close to $w$ in the same hyperplane and
off all the integral walls. Require in particular that every
strict comparison of $w(S)$ with an integer in $[0,n]$ retains
its sign. Variation of GIT gives a projective birational morphism
\[
 p:M_{w'}\longrightarrow M_w .
\]
Indeed \eqref{ineq} shows that $w'$-semistability implies
$w$-semistability, so the quotient map factors by the good quotient
property. The two projective varieties share the geometric quotient
of the uniform locus. Every $w'$-semistable point is stable, and
the tree charts in Section~\ref{descent} prove smoothness of $M_{w'}$.

\begin{theorem}\label{sharp}
The morphism $p$ is small if and only if for every proper nonempty
$S$ with $w(S)\in\ZZ$ and $d(S)\ne0$ one has
\begin{equation}\label{sign}
 (w'(S)-w(S))\,d(S)>0.
\end{equation}
Here small means $\operatorname{codim}\{x:\dim p^{-1}(x)\ge a\}>2a$
for all integers $a>0$.
\end{theorem}

\subsection{The local model}
Choose a closed semistable orbit representing $x\in M_w$ and
a matrix $Z$ in a chart of Lemma~\ref{chart}. Its bipartite
support graph has components $C_1,\ldots,C_s$, with $n_i$ row
and $k_i$ column labels, $m_i=n_i+k_i$. Both kinds are present
in every component by the positive margins. With the same symbols
for the associated subsets of the original column labels one has
$w(C_i)=n_i$, by summing the margins. Put
\[
 b_{ij}=n_i k_j,\qquad N=\sum_{i\ne j} b_{ij}.
\]
Near this point the quotient is an open in the product of a smooth
factor of dimension $\sum_i(n_i-1)(k_i-1)$ and
\begin{equation}\label{slice}
 \left(\bigoplus_{i\ne j}\CC^{b_{ij}}\right)
        /\!/\,((\CC^*)^s/\CC^*),\qquad
             x_{ij,h}\mapsto t_i^{-1}t_j x_{ij,h}.
\end{equation}
The quotient on the right is affine at character zero. Every
coordinate in a cross block is a separate arrow from $i$ to $j$.

Here are details of this Zariski product description.
The closed orbit in this toric chart admits a monomial of positive
degree with precisely its nonzero entries as support. Indeed if a
supported edge occurs in no feasible array, a supporting functional
of the smallest face of the cone of supported weights containing
$\theta_I$ is zero on that face and positive on the other
weights. It can be taken integral. Its one-parameter limit deletes
these last entries while keeping the semi-invariant defining the
chart nonzero. This contradicts closedness. A rational average
of feasible arrays then gives the asserted monomial. Localize at it
and normalize a spanning tree of each component. All its remaining
internal coordinates are free, with some inverted. The remaining
torus consists of scalars on the components acting precisely as
in \eqref{slice}, and the defining open of Lemma~\ref{chart}
is imposed by further localization. This proves the description.
Only products around directed cycles can survive as invariant
monomials of the cross coordinates, by decomposing a nonnegative
integral circulation into cycles. The quotient has dimension
$N-s+1$ since the strictly positive circulation obtained by adding
all directed two-cycles shows that the circulation lattice is
generated by nonnegative circulations. Thus the stratum with
the given component partition has codimension
\begin{equation}\label{cod}
 N-s+1 .
\end{equation}
In fact the stratum near $x$ is the smooth factor at the origin
of the affine quotient. Internal connectedness persists on the
chosen open and every nonzero closed cross orbit joins two or more
components. One may use the finitely many such support charts
as a refinement of this stratification.

\subsection{Acyclic supports and weights}
Fix the internal coordinates at $x$. Upstairs before the residual
torus quotient the fibre over $x$ is given by acyclic cross supports,
since all cycle monomials vanish. The pivots and inverted coordinates
used above remain available on the entire fibre by saturation.
Conversely every such acyclic choice gives an orbit over $x$.
Indeed its cross entries can be scaled to zero by increasing
exponents in topological order, with internal entries fixed. The
nonzero defining semi-invariant is unchanged because its residual
weight vanishes.

We check precisely which choices survive the perturbation.
For any label set $S$, the rank at a point $y$ over $x$ is at
least its rank at the chosen closed representative. Equality
$w(S)=\rk A_S(y)$ forces equality at the closed representative.
Its base polytope has $w$ in its relative interior, by closedness
of the semistable orbit. This last assertion also follows by using
a supporting functional on the Pl\"ucker coordinates exactly as
above. Thus a tight $S$ there has the same intersection size with
every basis. In particular exchanging a pivot and a nonpivot along
any nonzero entry preserves the size, so $S$ is a union of components.
Conversely all such unions are tight at the closed point. At $y$
the union remains tight precisely when there is no incoming cross
arrow from outside it. Indeed its pivot columns span the corresponding
coordinate subspace, and a column supported partly outside increases
the rank. It follows from \eqref{ineq} that $y$ is $w'$-stable exactly
when for every proper nonempty union $U$ with no incoming arrow,
\begin{equation}\label{incoming}
                    w'(U)-w(U)<0 .
\end{equation}
This also forces connectedness of the undirected cross support if
$s>1$, by considering a disconnected part and its complement.

Order the vertices of any such support topologically. Each proper
nonempty prefix $U$ satisfies \eqref{incoming}. Conversely, if an
order satisfies these prefix tests, take every forward arrow nonzero.
The only unions without incoming arrows are now prefixes, as
$b_{ij}>0$ for $i\ne j$. This gives a stable point. Let $F$ and $B$
be the total forward and backward multiplicities of an order.
Taking the quotient removes $s-1$ dimensions on all surviving supports.
Consequently
\begin{equation}\label{dimf}
 \dim p^{-1}(x)=\max_{\text{admissible orders}} F-s+1 ,
\end{equation}
where admissible means satisfying the prefix tests. At least one
such order exists, for example by placing negative values of
$w'(C_i)-w(C_i)$ before positive ones when $s>1$.

\begin{proof}[Proof of Theorem~\ref{sharp}]
Assume \eqref{sign}. Relabel the components in an admissible order.
Write $d_i=mn_i-nm_i$, $D_l=\sum_{i\le l}d_i$.
Then $D_s=0$ and $D_l\le0$ at every proper prefix by \eqref{incoming}
and \eqref{sign}. Summation by parts gives
\[
 m(F-B)=\sum_{i<j}(d_i m_j-d_j m_i)
       =\sum_{l=1}^{s-1}D_l(m_l+m_{l+1})\le0 .
\]
In particular $2F\le N$. For $s>1$, twice the fibre dimension
is at most $N-2s+2<N-s+1$. For $s=1$ the fibre is a point.
This proves smallness by \eqref{cod}.

If \eqref{sign} fails, replace $S$ by its complement if needed
to arrange $d(S)>0$ and $w'(S)<w(S)$. Take a configuration with
two uniform blocks on $S,S^c$ as in Section~\ref{descent}. Each
block is internally stable by strict positivity of the weights
and their strict upper bound. Their direct sum has a closed
semistable orbit since the product of the two base polytopes
contains $w$ in its relative interior. The order $S,S^c$ has
$F-B=d(S)\ge1$. The fibre dimension is $F-1>0$ and twice this
number is at least $F+B-1$, the codimension of the two-block
stratum. This violates smallness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C}]
On an integral wall the first-order term in $w'(S)-w(S)$ is
$\delta d(S)/m$. The second-order term makes the perturbation
generic and preserves every required sign. For $w=\bar w$ the
multiplicities $b_{ij},b_{ji}$ agree. In \eqref{slice} the
all-ones vector belongs to the circulation lattice. The relative
interior lattice points of the nonnegative circulation cone
are exactly this vector plus its semigroup, since the vector is
strictly positive. The affine toric Gorenstein criterion \cite{CLS}
therefore makes the base Gorenstein locally. Smallness excludes
exceptional divisors, so the canonical divisors agree by pullback
and the morphism is crepant.
\end{proof}

\paragraph{An asymmetric wall.}
Take $n=3$, $m=7$ and two blocks of sizes $2,5$ and ranks $1,2$.
Give them weights $1/2$ and $2/5$ per label. At the corresponding
closed orbit $F=3$, $B=2$ for the indicated order. The fibre has
dimension two if the first block loses weight and dimension one
if it gains weight. Its stratum has codimension four. The first
direction attains equality in the forbidden bound, explaining
why an arbitrary perturbation does not suffice.

\subsection{What happens at the first failure of smallness?}
The strict inequality in the definition of smallness matters for
the constant intersection complex. Replacing it by a weak inequality
gives the definition of a semismall map. For these perturbations
there is a sharp intermediate case.

\begin{corollary}\label{semi}
The map $p$ is semismall if and only if \eqref{sign} holds for
all walls with $|d(S)|\ge2$. In that case the only strata with
positive-dimensional fibres attaining equality in the semismall
bound are the two-block strata with $|d(S)|=1$ and the wrong sign
in \eqref{sign}.
\end{corollary}
\begin{proof}
For a two-block order the excess of twice the fibre dimension over
the codimension is $F-B-1$. As before, a wrong sign with $|d(S)|\ge2$
realizes a two-block stratum with $F-B\ge2$. Conversely, under the
stated sign condition, every admissible order has $D_l\le1$ at
every proper prefix. For $s\ge2$ the same summation by parts gives
\[
        m(F-B)\le\sum_{l=1}^{s-1}(m_l+m_{l+1})
                  =2m-m_1-m_s<2m .
\]
Integrality gives $F-B\le1$. The excess is $F-B-(s-1)$ and hence
strictly negative for $s\ge3$. Equality at two blocks occurs
exactly as stated. There $F=B+1\ge2$, giving positive fibre
dimension.
\end{proof}

\subsection{A local Hodge calculation}
Let $\mathcal A$ range over subsets of the individual cross arrows
that are acyclic and satisfy \eqref{incoming}, and put $t=uv$.
For the compactly supported Hodge--Deligne polynomial one has
\begin{equation}\label{local}
 E_c(p^{-1}(x);u,v)=
       \sum_{\mathcal A}(t-1)^{|\mathcal A|-s+1}.
\end{equation}
Each support with fixed internal coordinates gives a split torus of
the indicated dimension after normalizing a tree. Additivity gives
the formula, including the single-vertex case. For a small chamber
this computes the alternating Hodge polynomial of the local
intersection complex after compensating its dimension shift.
Indeed the small-map theorem identifies the normalized intersection
complex with the shifted direct image of the constant sheaf on
$M_{w'}$, compatibly with mixed Hodge structures
\cite{BBD,Sai}. In the two-block example the two possible fibre
polynomials are $1+t+t^2$ and $1+t$. Only the second computes that
local invariant.

This consequence concerns the constant intersection complex.
For a hypergeometric local system the behavior of coefficients
over the exceptional fibres must be checked separately.

\subsection{A positive formula for the local Betti numbers}\label{betti}
Purity for fibres of proper toric morphisms with simplicial source
is known in much greater generality \cite{dCMM}. We give an explicit
tree calculation here. It removes the alternating signs in
\eqref{local} and is valid on either side of an asymmetric wall.

Number the individual cross arrows $1,\ldots,N$ and choose heights
$h_e=2^e$. For every oriented spanning tree $Q$ of the underlying
multigraph satisfying \eqref{incoming}, solve
\[
 a_j-a_i=h_e\quad(e:i\longrightarrow j\text{ in }Q)
\]
by propagating from one root. The root potential cancels in every
difference. Define
\[
 \nu(Q)=\#\{e:i\longrightarrow j,\ e\notin Q,\ h_e<a_j-a_i\}.
\]
The arrows keep their given directions. A tree can use any one
of a family of parallel arrows.
\begin{proposition}\label{trees}
With rational coefficients the fibre has zero odd cohomology and
\[
 H^{2d}(p^{-1}(x))\simeq
       \bbQ(-d)^{\,\#\{Q:\nu(Q)=d\}}
\]
as Hodge structures. In a small chamber these dimensions give the
stalk dimensions for the constant intersection complex after the
usual dimension shift.
\end{proposition}
\begin{proof}
Work on the reduced fibre. Its support description and torus quotient
are given in Section~\ref{small}. Scaling each arrow by $t^{h_e}$
preserves this fibre and commutes with the component torus. On an
open with a prescribed nonzero spanning tree, normalize its entries
to one. The resulting weight of each other arrow is
$h_e-a_j+a_i$. This is nonzero because the largest power of two in
the chord and the tree path exceeds the sum of the others. Every
point has a nonzero spanning tree by connectedness. A fixed point
must consequently have precisely a tree as support, and that tree
must satisfy \eqref{incoming}. Conversely every such tree gives a
single fixed point.

Projectivity gives a limit as $t\to\infty$ for every point.
A point limiting to the fixed point $Q$ lies in its invariant tree
open. There all positive-weight coordinates must vanish. All
negative-weight coordinates are free. Indeed adding them to the
tree preserves stability since the sets without incoming arrows
can only decrease in number. Every added arrow strictly increases
$a_i$ along its direction, just as every tree arrow does, so no
directed cycle appears. The attracting set is therefore precisely
$\mathbb A^{\nu(Q)}$.

For clarity these affine pieces admit a closed filtration.
Put $\epsilon_i=w'(C_i)-w(C_i)$ and set $\eta=L'\epsilon$ for a
positive integer $L'$ clearing all denominators. The torus quotient of the arrow space for character
$\eta$ has exactly the stability test \eqref{incoming}. Indeed
a nonnegative flow of divergence (incoming minus outgoing) $\eta$
must have nonpositive sum on every set without incoming arrows.
Conversely a dual vector nondecreasing along every supported arrow
is a constant minus a nonnegative sum of indicators of its proper
lower sets. Its pairing with $\eta$ is nonnegative by these tests.
Cone duality gives the flow, rational by rationality of the cone.
All proper comparisons are strict when imposed, by genericity.
Thus the fibre is also the reduced fibre over the zero circulation
point of this toric quotient. Both descriptions take the geometric
quotient of the same stable acyclic locus, in the same tree coordinates.

The ring of semi-invariant monomials of weights $d\eta$, $d\ge0$,
is finitely generated by the lattice cone construction.
After setting the nonconstant cycle monomials to zero its degree
zero part is $\CC$. A sufficiently divisible Veronese gives a
projective embedding by monomials, equivariant for the height action.
Filter by the closed sets where all coordinates of weight greater
than a given bound vanish. At each successive difference projection
to the greatest remaining weight is the limit map. Its image is a
finite set of fixed points, so the difference is a disjoint union
of open and closed affine pieces. Compactly supported cohomology of
each such piece occurs only in degree $2\nu(Q)$ with Tate type
$(\nu(Q),\nu(Q))$. The exact sequence for each filtration step now
gives the claim by induction and properness. All terms in any
one degree have the same pure Tate type.
\end{proof}

\section{A global reduction and a sharp test for the operator ring}\label{global}
We now give a second treatment of the boundary. The input is the
entire frame system, so there is no choice of extension from a
smaller open. We first keep the algebra resulting from invariant
reduction. Then we ask whether its natural map after normalization
to operators on the invariant ring is an isomorphism.
This question matters even when the quotient is smooth.

\subsection{Operators and equations on the same quotient}
Let $P_w$ be the semistable space of full-rank frames, with map
$\pi:P_w\to M_w$. Put
\[
 \mathsf G=\big(\mathrm{GL}_n\times(\CC^*)^m\big)/
             \{(uI_n,u^{-1}\one)\},\qquad
 \chi(H,t)=\operatorname{tr}(H)+\sum_j\lambda_j t_j .
\]
The action is $A\mapsto g A\operatorname{diag}(t_j)$, with $t$
denoting Lie algebra coordinates in $\chi$. The trace condition
makes $\chi$ well defined on the quotient Lie algebra. For $\xi$
in this Lie algebra let $\xi_P$ denote the infinitesimal vector
field differentiating functions along its action.
In $\calD_{P_w}$ let $\mathcal J_\chi$ be the left ideal generated
by $\xi_P+\chi(\xi)$ and let $\mathcal K_\chi$ also include the
derivative minors of Section~\ref{equations}. Define
\begin{align}
 \mathcal A_\lambda&=\big(\pi_*(\calD_{P_w}/\mathcal J_\chi)\big)^{\mathsf G},
 &
 \mathcal E_\lambda&=\big(\pi_*(\calD_{P_w}/\mathcal K_\chi)\big)^{\mathsf G}.
 \label{reduction}
\end{align}
The group acts by transport of operators and fixes the formal
class of $1$. This definition of invariant reduction allows
infinitesimal characters $\chi$ which do not integrate to
single-valued group characters. For torus invariant operators
see also \cite{MV}.

\begin{proposition}\label{reduced}
The first sheaf in \eqref{reduction} is a filtered algebra and
the second a cyclic left module over it. On each $D_+(s)$ of
Lemma~\ref{chart}, set $V=\{Z:f_{I,s}(Z)\ne0\}$ and let
$J_I$ be the left ideal in $D(V)$ of the Euler equations
\eqref{H} with constants brought to the left. Let $K_I$ also
contain the GKZ boxes. Then
\[
 \mathcal A_\lambda(D_+(s))\simeq (D(V)/J_I)^T,\qquad
 \mathcal E_\lambda(D_+(s))\simeq (D(V)/K_I)^T .
\]
These identifications commute with restriction and hence specify
the same module under all changes of pivot.
\end{proposition}
\begin{proof}
The inverse image of $D_+(s)$ is the affine product
$\mathrm{GL}_n\times V$. Both ideals are group stable. The derivative
minors transform among themselves under change of basis and by
their column weights under scaling. Operators carry a rational
group action, as is seen directly from the coordinates on the
principal open $s\ne0$. Affineness and exactness of invariants
for reductive groups in characteristic zero give invariant lifts.
Each invariant lift commutes with every $\xi_P$, so right
multiplication by it preserves the left ideal $\mathcal J_\chi$.
Thus the invariant part of this ideal is two-sided in the invariant
algebra. It acts by zero on invariant classes modulo
$\mathcal K_\chi$, again by using invariant lifts. This proves the
algebra, filtration and cyclic module assertions locally. The same
argument works after inverting an invariant function, since
operators localize and invariant denominators can be cleared.

First take invariants under left $\mathrm{GL}_n$. In coordinates
$(B,Z)$ the row vector fields span the tangent directions of $B$.
The quotient by the row ideal is $\OO(\mathrm{GL}_n)\otimes D(V)$
on the class $e$. Indeed move all row derivatives to the right and
apply the row equations. Uniqueness follows by conjugating the
row equations by the determinant as in Proposition~\ref{cancel},
which gives the ordinary trivial connection. The action by
transport fixes $e$, so invariants pick out the coefficient
independent of $B$. These classes are represented by the
subalgebra $D(V)$ with its usual product and order filtration.

On this representative the remaining infinitesimal relations are
$-R_i-1+\lambda_i$ and $C_j+\lambda_j$ as computed in
Proposition~\ref{cancel}. Indeed the pivot Euler operator minus its
$Z$ term is the right column scaling field of $B$, a regular linear
combination of the row fields with coefficient matrix of trace
one. Thus its difference from $-1$ belongs to the row ideal.
The boxes reduce to the $Z$ minors by the same left-ideal
elimination. These remaining generators involve $Z$ alone, so
modulo the row ideal their left multiples give exactly
$\OO(\mathrm{GL}_n)\otimes J_I$ or
$\OO(\mathrm{GL}_n)\otimes K_I$, respectively. Taking invariants
under the residual column torus proves the formulas. They come from
a single pair of sheaves on $P_w$ and hence satisfy the overlap
condition.
\end{proof}

\subsection{Zero character and the residual arrows}
Suppose \eqref{wall} holds. On a gauge open of Section~\ref{descent}
define the automorphism of differential operators
\[
 f\longmapsto f,\qquad \partial\longmapsto
                \partial-\omega_s(\partial)
\]
for functions and vector fields, respectively. Closedness of
$\omega_s$ preserves Lie brackets and the opposite form gives the
inverse. This automorphism commutes with the group action, because
the minors in the logarithmic differentials are semi-invariants.
It sends each $\xi_P+\chi(\xi)$ to $\xi_P$. This explains the
minus sign and identifies the local operator algebra with the
zero-character reduction. Its map to operators on the quotient
ring is restriction to invariant functions. On overlaps the
comparison is twisted by the logarithmic changes of
Section~\ref{descent}.

At a closed orbit use the forest localization of \eqref{slice}.
The frame directions and the torus setting the forest entries to
one give product factors. The latter splitting is integral since
one can solve for the scalars successively along each tree,
fixing one root scalar per component. Reducing these free factors
at zero removes their derivatives and then their coordinate
functions by invariance. The remaining smooth internal factor
has the ordinary algebra of differential operators, tensor the
invariant reduction of the arrows in \eqref{slice}. Indeed before
localization one expands in the internal coordinates and their
derivatives, on which the residual torus acts trivially. The
same splitting for operators on the product quotient follows
by taking iterated commutators with the internal coordinates and
subtracting the corresponding ordinary derivatives. The operators
left commuting with these coordinates act coefficientwise on the
arrow ring. Only finitely many internal monomials occur for each
such operator, since the module of principal parts of its order
is finite over the arrow ring. Further invariant principal
localizations preserve these descriptions.

\begin{theorem}\label{arrows}
The natural zero-character restriction at the closed orbit
in \eqref{slice} is an isomorphism except precisely in the case
\[
 s=2,\qquad \min(b_{12},b_{21})=1 .
\]
In the exceptional case the map fails to be surjective even on
the stalk.
\end{theorem}
\begin{proof}
There are no cross variables for $s=1$. If $s\ge3$, every arrow
is contained in a two-cycle. After deleting any one arrow, every
remaining arrow is still contained in a directed cycle, since
a return path via a third vertex is available. For $s=2$ with
both multiplicities at least two this property holds by choosing
a parallel return arrow. The proof of Proposition~\ref{rad}
therefore applies with the following details. The sum of all
two-cycles replaces the all-ones circulation and is strictly
positive. For each arrow the sum of cycles avoiding it is positive
on all the other arrows. The coordinate form is primitive by a
two-cycle through that arrow. These are exactly the positivity,
distinctness and integrality facts used in the falling factorial
argument. Consequently it gives the asserted isomorphism.

In the remaining case orient the single arrow as $x$ and write
the reverse arrows as $y_1,\ldots,y_b$. A monomial is invariant
precisely when its $x$-exponent is the sum of its $y$-exponents.
Thus the invariant ring is polynomial on $u_j=xy_j$. An invariant
operator with degree shift $-e_1$ on the $u$ monomials must lower
both the $x$- and $y_1$-exponents by one. Its Laurent coefficient
is divisible by $\vartheta_x\vartheta_{y_1}$. On the invariant
ring this becomes
\[
       (\vartheta_{u_1}+\cdots+\vartheta_{u_b})\vartheta_{u_1}.
\]
The operator $\partial_{u_1}$ has coefficient just
$\vartheta_{u_1}$. Hence it is missing. If there were a lift
locally, clear the invariant denominators by left multiplication
with a function nonzero at the vertex. Apply the resulting
operator to functions of $u$ alone and evaluate the smooth
coordinates at the chosen point. The degree shift $-e_1$ still
has coefficient a nonzero constant times $\vartheta_{u_1}$,
which gives the same contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{D}]
Proposition~\ref{reduced} proves the presentation without a
condition on $\lambda$. For the second assertion, after the
specified regular gauges, apply Theorem~\ref{arrows}. Relabel a
bad two-block orbit so $n_1k_2=1$. Then $n_1=k_2=1$,
$|C_1|=1+(k-1)=k$ and $w(C_1)=1$. Conversely any such set and
its complement support the two uniform blocks of ranks $1,n-1$
used in the necessity proof of Theorem~\ref{sharp}. The weight
bounds imply $k\ge2$ and $n\ge2$. The multiplicities are $1$ and
$(n-1)(k-1)$, as required. For equal weights the bad equation
is $nk=n+k$, equivalent to $(n-1)(k-1)=1$. Its unique positive
integral solution is $n=k=2$.
\end{proof}

For an unequal-weight example take
$w=(1/4,1/4,1/4,1/4,2/3,2/3,2/3)$ with $n=3,m=7$ and
$\lambda=w$. A four-label set has weight one. Its slice has one
arrow against six. The invariant ring in the transverse direction
is smooth of dimension six. Even here, existence of a regular
scalar gauge does not predict surjectivity on differential
operators. The half-weight $E(3,6)$ and $E(4,8)$ cases satisfy
both tests. In these cases there is a local cyclic presentation
over the ring of operators on each sufficiently small coarse chart
in addition to the homogeneous GKZ presentation.
Proposition~\ref{reduced} does not identify this invariant reduction
with the middle extension of Section~\ref{descent} at a singular
point.

\subsection{When does the small resolution preserve the canonical divisor?}
The same exceptional walls have a second interpretation. Recall
that a normal variety is $\bbQ$-Gorenstein when a positive
multiple of its canonical Weil divisor is Cartier.
\begin{corollary}\label{gor}
The quotient $M_w$ is $\bbQ$-Gorenstein if and only if it is
Gorenstein, and these properties hold precisely under the following
test. Every proper nonempty $S$ with $w(S)\in\ZZ$ must satisfy
at least one of
\[
 d(S)=0,\qquad
 (w(S),|S|)=(1,k),\qquad
 (w(S^c),|S^c|)=(1,k).
\]
In that case every small perturbation resolution in
Theorem~\ref{sharp} is crepant.
\end{corollary}
\begin{proof}
At a two-block point with a single arrow on one side, the transverse
space is affine space by the calculation in Theorem~\ref{arrows}.
It is therefore smooth. For every other slice with $s\ge2$, each
coordinate vanishing defines a distinct facet of the circulation
cone, by the construction of positive circulations avoiding an
arrow. There are no further facets since the cone is cut out by
coordinate inequalities on the circulation space. Each coordinate
has primitive restriction to the lattice by a two-cycle.
The affine toric Cartier criterion \cite{CLS} at the vertex
requires a rational circulation with value one on all these
primitive facet forms for the canonical divisor to be
$\bbQ$-Cartier. Indeed the toric anticanonical divisor has
coefficient one on every invariant prime divisor, so a rational
local character must have these pairings. The only possible vector
is the all-ones vector, already integral. Its outgoing minus incoming
total at component $i$ is
\[
 n_i(k-k_i)-k_i(n-n_i)=mn_i-nm_i=d(C_i).
\]
It is a circulation exactly when all these numbers vanish. In this
case the interior lattice points are its translate of the semigroup,
so the slice is Gorenstein. The smooth product factor preserves
the criterion, as one can also see by adding free coordinates
in the toric chart.

Every integral wall occurs at a two-block point with uniform
blocks as above. This proves necessity. For sufficiency, in a slice
with at least three components no component can satisfy the second
or third alternative. Such a split would require either the sum of
the $k_j$ outside the component, or the sum of the $n_j$ outside it,
to be one. Thus $d(C_i)=0$ for each component there. The two-block
slices were already treated and one block gives a smooth chart.
Finally, smallness leaves no exceptional divisors on which a
discrepancy could be supported.
\end{proof}

\section{Graphs of pencils and cyclic periods}\label{graph}
Consider a loopless directed multigraph on $n\ge2$ vertices with
$m$ labelled edges. To $e:i\to j$ associate the form
$X_i-a_eX_j$, $a_e\in\CC^*$. Use the usual gain convention that
traversing an edge in reverse inverts its label. A cycle of the
underlying multigraph is balanced if its gain product equals one
\cite{Zas}. A connected edge set is balanced if all its cycles are.
For this section take positive rational weights $w_e<1$ of total $n$.

\begin{proposition}\label{gain}
Semistability is equivalent to the two tests
\begin{enumerate}
\item The total weight of edges internal to any vertex subset $U$
is at most $|U|$.
\item Every nonempty connected balanced edge set on $U$ has
weight at most $|U|-1$.
\end{enumerate}
If there is no balanced cycle and the outgoing weights at each
vertex sum to one, the point is always semistable. It is stable
exactly when the directed graph is strongly connected.
\end{proposition}
\begin{proof}
On a connected support, a vector annihilated by all the forms is
determined by its value at one vertex. Propagating along a tree
leaves that value free exactly when all cycles are balanced.
The rank is therefore $|U|-1$ in the balanced case and $|U|$
otherwise. Distinct connected components contribute additively,
giving the two tests by \eqref{ineq}. The full set necessarily has
rank $n$ when these tests hold.

With no balanced cycle, a balanced connected subset is a tree,
whose edge weight is strictly smaller than its rank. The first test
follows by summing the outgoing weights. Equality for an edge
subset of full rank on its own connected support forces that
subset to contain all outgoing edges of its vertices. A proper
nonempty set of vertices closed under outgoing edges exists exactly
when the graph is not strongly connected. Its outgoing edges give a
tight proper set. Conversely any tight proper set has a component
with such a proper closed vertex set, since equality on all vertices
would require every edge.
\end{proof}

The generating function now takes a graph form. Assume
$\sum_{e:i\to j}\lambda_e=1$ at each tail $i$, with the sum over
all outgoing edges at that tail. With $X_n=1$ on the torus and
$|a_e|<1$ one has
\begin{align}
 \frac1{(2\pi\mathrm i)^{n-1}}
 \int_{|X_i|=1}\prod_{e:i\to j}
 (1-a_e X_j/X_i)^{-\lambda_e}
 \bigwedge_{i<n}\frac{\dd X_i}{X_i}
 &=
 \sum_{\substack{u\in\mathbb N^m\\\partial_\Gamma u=0}}
      \prod_e\frac{(\lambda_e)_{u_e}a_e^{u_e}}{u_e!},
 \label{flow}
\end{align}
where $\partial_\Gamma$ is the signed vertex-edge incidence matrix.
Indeed the binomial series converge absolutely and the constant
coefficient imposes equality of incoming and outgoing totals.
The last vertex equation follows from the others. Here
$(\lambda)_k$ is the rising factorial. The outgoing sum condition
turns the left side into a period of the projective hyperplane
integrand on this family, because factoring the tails produces
the logarithmic denominator.

On a directed cycle with $r_i\ge2$ parallel edges per step the
totals are a common integer $k$. The series becomes
\[
 \sum_{k\ge0}\prod_i [z^k]\prod_{e:i\to i+1}
                     (1-a_e z)^{-\lambda_e}.
\]
Two weights $1/2$ per step recover products of trinomial coefficients.
Distinct gains in each row and no transversal product one exclude
every balanced cycle for $n\ge3$. For $n=2$ the same conditions
address parallel and oppositely directed edges. Thus the cyclic
period family of \cite{Cyc} with row sums one and positive weights
is on the stable quotient for $w=\lambda$ even in dimensions where
the ambient configuration is on the discriminant.

For an explicit chart take one gain $a_i$ in each row as pivot.
Write $P=\prod_i a_i$, $B e_i=e_i-a_i e_{i+1}$, with cyclic subscripts.
Then $\det B=1-P$ and a nonpivot gain $b$ in row $i$ gives
\[
 B^{-1}(e_i-b e_{i+1})=
 e_i+\frac{a_i-b}{1-P}\sum_{h=0}^{n-1}
       \left(\prod_{l=1}^{h}a_{i+l}\right)e_{i+1+h}.
\]
This follows from the geometric progression for the weighted shift
whose $n$th power is $P$ times the identity. For two gains per row
the nonpivot columns have determinant $(1-\prod_i b_i)/(1-P)$
with the cyclic ordering. This is the Birkhoff chart at every size.

\paragraph{Three ranks.}
There is also a separate sparse GKZ description of \eqref{flow}
obtained by varying the two coefficients in each form.
For a connected underlying graph the rank of this system is the
number of spanning trees counting the edge labels. Indeed its
configuration consists of $(e_e,e_i),(e_e,e_j)$ for each edge.
It is again a bipartite incidence configuration, so the argument
after Proposition~\ref{cancel} gives the volume formula for rank.
The Euler equations follow from rescaling forms and projective
coordinates. The boxes follow by coefficient differentiation,
as both terms use each form and each variable equally often.
For the volume, project onto the simplex with barycentric
coordinates $t_e$ for edges. Each fibre is the sum of segments
$t_e[e_i,e_j]$. In the sum-zero vertex lattice the ordinary
volume is $\sum_{\text{trees }F}\prod_{e\in F}t_e$ by the
zonotope volume formula. The edge differences of a tree have
determinant of absolute value one by deleting leaves, and dependent
sets contribute zero. The projection splits the affine volume
lattices because choosing one endpoint in each row gives a section
and all edge differences generate the sum-zero lattice.
Integrating a square-free tree monomial over the simplex gives
$1/(m+n-2)!$, cancelled by the volume normalization.
In a cycle with two parallel edges per step one omits one step
and chooses one of the two parallel edges at every remaining step.
For six lines arranged in three cyclic pairs the sparse rank is
$3\cdot2^2=12$, whereas the full $E(3,6)$ system has rank six.
For four pairs the tree formula gives $4\cdot2^3=32$, whereas the full
Grassmannian system has rank $\binom63=20$.
The compact character calculation of \cite{Cyc} gives twelve.
The atlas does not identify the inverse image of a differential
module across a characteristic locus with the compact period
variation. The role of the atlas is to place the cyclic families and their
specializations on a common parameter space. For instance, relations
between gains can select a reciprocal subfamily. A correspondence
cutting out an elliptic factor of its compact cohomology involves
a further construction. Neither such a correspondence nor the
integral Frobenius action on that factor follows from the ambient
rank. In particular stability does not imply transversality.

\section{Which corners have just one logarithm-free solution?}\label{corners}

We next separate two questions about a secondary fan. First one may work
in a single pivot and study the actual local solutions at its boundary.
The relation between different pivots will be addressed separately.
Hosono, Lian and Yau \cite{HLY} developed the theory of maximal degeneracy
for GKZ systems. For the double sextic, compare the power series and
logarithms in \cite[Proposition~3.6]{HLTY}. Here we give a test in
terms of the triangulation, including a converse. We specify the
logarithm condition since being a nonintegral power and containing a
logarithm are different phenomena.

Let $A$ denote the row and column sum map on $n$ by $k$ matrices, with
one redundant equation removed. Write $L=\ker_\ZZ A$,
$D=(n-1)(k-1)$, and let $\beta$ be the margins in \eqref{H}.
Use lower faces and let $\mathcal T$ be a regular triangulation of
$\Delta_{n-1}\times\Delta_{k-1}$. Work at any toric corner from a
full-dimensional smooth cone refining its closed secondary cone.
Equivalently the $D$ primitive directions are a basis of $L^\vee$.
There is no ramified cover of the torus in this convention.
Choose a monomial section and remove any one Euler factor $Z^\eta$,
$A\eta=\beta$. Changing this factor changes all monodromy characters
by the same character.

Call a solution logarithm-free if it is a simultaneous eigenvector
for the $D$ local monodromies. We count the dimension of the span of
these solutions. Indeed, after a power is removed, such a solution
is single-valued and meromorphic across the coordinate boundary, by
regular singularity. Thus our test detects fractional powers as well.
To see that the punctured polydisc may be used here, every square
submatrix has a unique minimum-cost matching in the interior of the
secondary cone. A tie would give two minimizing convex decompositions
of the point of equal margins on that face, impossible in a triangulation.
All cost differences from the minimum are nonnegative on the closed
cone and nonzero somewhere on the chosen full cone. Each minor is
therefore a monomial times a unit near the corner. The GKZ singular
locus on the torus is avoided, since a face polynomial is bilinear
and a singularity requires its matrix to have both a right and a
left kernel. We use the GKZ discriminant description \cite{GKZ}
and regularity of homogeneous systems \cite{Hotta}.

\begin{theorem}[A matching test]\label{matching}
Suppose $n,k\ge2$ and all row and column parameters in \eqref{H}
are nonintegral. For the following equivalence also assume
$0<\lambda_a<1$ for every label. The logarithm-free space is a line
if and only if $n=k$ and there is a perfect matching $P$ contained in
every maximal simplex of $\mathcal T$, with
\[
                      1-\lambda_i=\lambda_j \quad ((i,j)\in P).
\]
With the Euler exponent supported on $P$ the line is generated by a
power series of constant term one and all local monodromies are
unipotent. More generally, without the range restriction, necessity
still gives a common perfect matching with the displayed equations
modulo $\ZZ$, and exact equality still suffices.
\end{theorem}

\begin{proof}
A maximal simplex is a spanning tree $T$ of the complete bipartite
graph. Indeed the dependencies are alternating cycles and a forest
extends to a tree. Solving the vertex equations by removing leaves
shows that the tree columns give a lattice basis. Let $\alpha^T$
be the solution of $A\alpha=\beta$ supported on $T$.

\smallskip\noindent\emph{Step 1. Each tree character occurs, even
at resonance.} For a generic one-parameter perturbation $\beta(u)$
with $\beta(0)=\beta$, put $a=\alpha^T(u)$. Use the classical series
\[
 Z^a\sum_{\substack{\ell\in L\\\ell_e\ge0\ (e\notin T)}}
 \frac{Z^\ell}{\prod_e\Gamma(1+a_e+\ell_e)} .
\]
The gamma recursion proves the box equations term by term, extending
the sum by zero at negative off-tree indices. The Euler equations
hold on every term. To check convergence uniformly near $u=0$, each
off-tree unit vector has a unique completion in $L$. Its cost is
strictly positive in the interior of the secondary cone by the
supporting plane of $T$. Its monomial thus vanishes at the corner.
All terms are products of powers of these $D$ monomials. Write
$b=\sum_{e\notin T}\ell_e$. All $|\ell_e|$ are $O(b)$.
For a bounded complex shift the reciprocal gamma factors at positive
integer shifts $p$ are bounded by $C^{p+1}/p!$, and at shifts $-p$
by $C^{p+1}p!$, by recursion from a fixed compact set. The positive
and negative index totals agree, say $q$, so the factorial ratio is
at most $q!/\prod_{\ell_e>0}\ell_e!\le (nk)^q$.
This proves normal convergence of the power series in a common
neighbourhood. The constant coefficient is generically nonzero.
Divide by the smallest order of vanishing in $u$ among all
coefficients and specialize. The resulting function is nonzero
since different $\ell$ give distinct monomials. No logarithm is
introduced, since every lower Taylor coefficient of the series
vanishes before multiplication by $Z^a$. Its exponent is
$\alpha^T(0)$.

\smallskip\noindent\emph{Step 2. Necessity.}
Two tree exponents give the same character exactly when their
difference belongs to $L$, by the lattice basis convention.
If there is just one line, the fractional parts of the exponents
are consequently the same on all trees. The edges with nonintegral
entries belong to every tree and cover every vertex by the
nonintegral margin assumption. No two common edges can meet.
Indeed, take their square with any other row or column. One of the
two square diagonals is absent from the triangulation. Its endpoint
on the common row or column would then be a common vertex unable
to occur with the opposite endpoint. This contradicts extension
of that opposite vertex to a maximal simplex. Hence the common
edges form a perfect matching and their margins agree modulo
integers. In the stated open range they agree exactly.

\smallskip\noindent\emph{Step 3. Sufficiency.}
With exact matching all tree exponents are the same matrix $\alpha$
supported on $P$. Take any simultaneous eigenfunction and restore
its Euler factor. Its Laurent expansion has exponents in one
translate of $L$, bounded below in the corner coordinates.
Choose an interior direction generic on $L$ and take its unique
lowest term, of exponent $a$. This is possible since all $D$
coefficients of the direction in the corner basis are positive.
For a simple alternating circuit with higher-cost side $U$ and
lower-cost side $V$, multiply the box by $Z^{\one_U}$. It reads
\[
 \prod_{e\in U}\vartheta_e f
   = Z^{\one_U-\one_V}\prod_{e\in V}\vartheta_e f,
           \qquad \vartheta_e=z_e\partial_e .
\]
Thus $\prod_{e\in U}a_e=0$. The support of $a$ lies in a lower
simplex. In detail, put unit flow on this support, zero elsewhere,
and minimize cost at its margins. A cheaper feasible flow would
give a difference decomposing into alternating cycles, with at
least one cost-decreasing cycle removing only supported entries.
The last equation excludes this. The minimizing flow lies on a
lower face by the supporting-plane criterion. Extend the face to
a tree. The Euler equations give $a=\alpha$. Two independent
eigenfunctions would have the same character and lowest exponent.
Cancelling their lowest terms contradicts the same argument for
their difference. Finally a commuting family of complex matrices
has a joint eigenvector in every nonzero joint generalized
eigenspace. Thus after division by $Z^\alpha$ the monodromies are
unipotent. The tree series has nonzero constant term for nonintegral
matching entries and gives the normalized generator.
\end{proof}

\subsection{Concrete cones and a positive real period}
Number the matched rows and columns alike and write $c_{ij}$ for
the height on entry $z_{ji}$, so $i$ indexes a linear form. Subtract
the diagonal costs from the respective forms. This leaves $c_{ii}=0$
and a residual freedom to add potential differences.
\begin{proposition}\label{triangles}
For an interior height of a regular triangulation the diagonal
belongs to every maximal simplex precisely when
\[
     c_{ij}+c_{ji}>0,\qquad
     c_{ij}<c_{ih}+c_{hj}\quad (i,h,j\text{ distinct}).
\]
Every sufficiently small generic perturbation of constant off-diagonal
cost one works in every size.
\end{proposition}
\begin{proof}
Consider rows $i,h$ and columns $h,j$ of the transposed cost array,
allowing $j=i$. The selected square diagonal must contain $(h,h)$
if this edge is common. This gives the inequalities. Conversely a
tree omitting $(h,h)$ contains some $(h,j)$ and $(i,h)$ since it
spans. This is the excluded square diagonal. Strict inequalities
hold near the indicated array and a generic perturbation removes
all circuit ties.
\end{proof}

For $\gamma_i=1-\lambda_i$ on the pivot labels, equal to the
corresponding nonpivot exponents, the normalized series is explicitly
\[
 \ct_{X}\prod_i\left(1+\sum_{j\ne i}
             \frac{z_{ji}X_j}{z_{ii}X_i}\right)^{-\gamma_i}.
\]
The constant term imposes equality of outgoing and incoming totals.
The multinomial coefficients agree with the gamma recursion of
Step 1 since the diagonal indices are minus those totals.
This also describes the common logarithm-free period in all the
chambers of Proposition~\ref{triangles} for the same matching.

\begin{theorem}[Top logarithm and its coefficient]\label{leading}
Let $0<\gamma_i<1$, $k=n$, and take any rational heights with
a unique minimizing perfect matching, paired as above. After
permutation, subtraction of diagonal costs and a potential change,
assume $c_{ij}>0$ for $i\ne j$. Put $z_{ii}=1$ and
$z_{ji}=a_{ij}t^{c_{ij}}$ with $a_{ij}>0$ generic, $0<t<1$.
Write $d=n-1$, $y_n=0$ and
\[
 P(c)=\{y\in\mathbb R^d:y_j-y_i\le c_{ij}\ (i\ne j)\}.
\]
The normalized positive chamber integral satisfies
\begin{align}
 J(t)&=\int_{\mathbb R^d}
 \prod_i\left(1+\sum_{j\ne i}a_{ij}t^{c_{ij}}
                      e^{x_j-x_i}\right)^{-\gamma_i}
                  \dd x_1\cdots\dd x_d,\qquad x_n=0,\notag\\
 \lim_{t\to0^+}\frac{J(t)}{\log^d(1/t)}
     &=\operatorname{vol}_d P(c)>0. \label{growth}
\end{align}
For half exponents the unipotent monodromy logarithm $N$ after
finite base change on the middle anti-invariant cohomology of the
double cover satisfies $N^{d}\ne0$ and $N^{d+1}=0$.
\end{theorem}
\begin{proof}
Uniqueness means every nontrivial directed simple cycle has
positive total cost, by decomposing permutations. Subtract a small
positive rational number from every off-diagonal cost. The new
graph has no negative cycle, so shortest distances from a chosen
root satisfy the corresponding difference inequalities. Subtract
their differences from the original costs to obtain the asserted
positive representative. This change is a translation in the
integral and translates $P(c)$.

In projective coordinates $X_n=1$, $X_i=e^{x_i}$ take the standard
projective volume numerator and divide by
\[
        \prod_i X_i^{1-\gamma_i}
          \left(X_i+\sum_{j\ne i}a_{ij}t^{c_{ij}}X_j\right)^{\gamma_i}.
\]
The powers of $X_i$ cancel the Jacobian, giving $J(t)$. On the
closed positive projective simplex the second forms never vanish.
The coordinate faces have normal crossings and exponents less
than one. The chamber is therefore a convergent twisted period.
Explicitly, truncate by collars of thickness $\epsilon$ at the
faces. Cap each cut by the small normal circle with coefficient
inverse to its monodromy minus one, choosing the boundary-cancelling
orientation. At intersections take the products of these caps.
Their boundaries cancel by the product rule. Their integrals tend
to zero by factors $O(\epsilon^{\gamma_i})$. This gives a compact
loaded cycle locally constant under transport. Thus differentiation
of the homogeneous integral gives \eqref{H} and the boxes, using
row rescaling and the exchange of mixed derivatives.

Write $R=\log(1/t)$ and put $x=Ry$. Away from the finitely many
walls the new integrand tends to $\one_{P(c)}$. If
$M=\max_i y_i-\min_i y_i>\max c_{ij}$, the factor indexed by a
minimum, using the summand indexed by a maximum, bounds the
product above by
$C\exp[-(\min_i\gamma_i)(M-\max c_{ij})]$ for $R\ge1$.
Since $y_n=0$, this tail is integrable. Dominated convergence
proves \eqref{growth}, and strict positivity and boundedness of
the polytope follow from the inequalities in both directions.

For the last assertion clear denominators first. For generic
coefficients every minor is nonzero on a sufficiently small
punctured disc, since each initial determinant is a nonzero
polynomial in independent coefficients. The branch divisor there
has simple normal crossings. On the complement the sign local
system has clean extension, since at every boundary point a
normal punctured disc has monodromy $-1$ and zero local cohomology.
Thus compactly supported and ordinary cohomology agree. This is
also the anti-invariant cohomology of the finite double cover
by proper base change, since the branch fibres have no sign part.
It is a pure variation of weight $d$. Indeed on the smooth
unramified cover the map from compact to ordinary cohomology
factors through the middle cohomology of a smooth projective
compactification, obtained relatively after shrinking the curve.
The sign part is therefore a subquotient of this pure variation.
The capped integral with its square root is a period there.
The geometric monodromy theorem and regularity
\cite{Del,Sch} give $N^{d+1}=0$ and, after unipotent base change,
a polynomial in $\log t$ with meromorphic coefficients of degree
at most the largest $b$ with $N^b\ne0$. Indeed the algebraic
section is meromorphic in the canonical extension and horizontal
transport contributes the exponential of a scalar multiple of
$N\log t$. A polar leading term would grow faster than
\eqref{growth}. The nonzero limit forces degree at least $d$.
\end{proof}

The two tests are distinct. In size three set all off-diagonal
costs to one except $c_{13}=3$, then perturb generically by less
than $1/10$. The diagonal is uniquely minimal, but the detour via
$2$ costs less. The top logarithm persists although the full
corner has several logarithm-free characters. For $n=2$ the
polytope is an interval of length $c_{12}+c_{21}$. With constant
off-diagonal cost one it has volume $n$ in every size: partition
according to the minimum coordinate, subtract that minimum and
use the remaining $n-1$ coordinates in $[0,1]$. The coordinate
change in each piece is unimodular. These calculations concern
local monodromy and period growth. They do not by themselves
identify an integral mirror map or classify boundary points of
all compactifications.

\begin{corollary}[Independence of the monodromy directions]\label{independence}
At each smooth corner in the matching test with half exponents,
the $D=(n-1)^2$ logarithms of geometric monodromy on the middle
sign part are linearly independent over $\mathbb R$ after unipotent
base change. Each strictly positive combination has nilpotency
index $n$.
\end{corollary}
\begin{proof}
Choose integral lifts $c^{(r)}$ of the corner basis with diagonal
zero, and write the coefficients as monomials in $s_r$ times
positive constants. Negative powers in an individual entry cause
no problem on the punctured polydisc. All minors are monomials
times units as above. On this open the sign cohomology is a
geometric variation: the union of hyperplanes in the projective
bundle is a relative normal crossings divisor and the sign system
is obtained from a finite cover. One can also compactify the cover
smoothly over this open by the same procedure on each fibre.
Blow up pair intersections of branch components successively,
removing the even exceptional multiplicity two from the branch.
The branch components remain smooth with normal crossings, and
each processed pair becomes disjoint. The final cover branched over
disjoint smooth components is smooth. The clean sign part injects
into its middle cohomology since compact-to-ordinary cohomology
is an isomorphism on that part. This gives the weight and regularity
assertions used here in several variables.

Make a common power substitution $s_r=u_r^e$ so the commuting
monodromies are unipotent, with logarithms $N_r$. Restriction to
curves $u_r=t^{b_r}$, $b_r$ positive integers, gives
$(\sum b_r N_r)^{d+1}=0$. Polynomiality therefore kills all
products of length $d+1$. In a flat basis the positive period on
the positive real sector has an expansion
\[
       J(u)=\sum_{q\in\ZZ^D}u^q P_q(\log u)
\]
with exponents bounded below componentwise. The coefficients come
from pairing a fixed vector, the exponential of
$\pm\sum_r N_r\log u_r/(2\pi\sqrt{-1})$, and a meromorphic section
in the regular singular extension \cite{Del}. In particular each
$P_q$ has degree at most $d$ and is invariant under translation by
any vector $v$ with $\sum v_rN_r=0$. Meromorphy here uses the
algebraic de Rham section given by the top form and the algebraic
regular singular extension along the coordinate boundary.

No nonzero $P_q$ has a negative exponent in its index $q$.
Otherwise one can choose positive rational $b$ giving a unique
negative minimum of $b\cdot q$ with a nonzero leading polynomial
on that ray. Indeed only finitely many componentwise minimal
indices matter, by the ascending chain condition for monomial
ideals. A negative coordinate can be emphasized by a large
positive weight, and the remaining finitely many ties and polynomial
zeros avoided by a small perturbation. Such a term contradicts
\eqref{growth}. Hence the top homogeneous part of $P_0(-b)$ is
\[
               V(b)=\operatorname{vol}_d P\left(e\sum_r b_rc^{(r)}\right)
\]
for positive rational $b$ and then for all positive real $b$ by
continuity. The volume is positive, so $(\sum b_rN_r)^d\ne0$.

If $\sum v_rN_r=0$, take $b'=b+\delta v$ still strictly positive.
The volumes for $b,b'$ and their midpoint are equal. The midpoint
polytope contains the Minkowski average of the two endpoint
polytopes by their defining inequalities. Equality in the
Brunn--Minkowski inequality \cite{Schneider} implies the endpoints
are translates, since they have equal positive volume.
Every cost is recovered as the maximum of $y_j-y_i$:
take $y_h=c_{ih}$ and translate to $y_n=0$, using
Proposition~\ref{triangles} to check feasibility. Translation
therefore changes costs only by potentials. The basis property
gives $\delta v=0$, as required.
\end{proof}

\section{Recovering the secondary compactification from pivots}\label{fans}

Changing a pivot can introduce a determinant. One cannot glue all
the ambient tori by linear changes of monomials. The appropriate
question is which secondary data recover a compactification of the
\emph{same realization space}. Kapranov \cite[Propositions~1.4.10
and 1.4.12]{Kap} constructed the individual tangent maps for the
Grassmannian Chow quotient. We use all the vertex figures at once.
The input on the Dressian is due to Olarte, Panizzut and
Schr\"oter \cite[Corollary~13 and Theorem~14]{OPS}.

Let $M$ be any matroid with bases $\mathcal B$, rank $n$ and base
polytope $P_M$. We may omit loops and coloops and take a point as
a trivial case. Mod out heights on the bases by affine functions
$h_I=b+\sum_{i\in I}p_i$. For $I\in\mathcal B$ let $\Gamma_I$
have edges $(i,j)$ with $i\in I$, $j\notin I$ and $I-i+j\in\mathcal B$.
Use its edge configuration $e_j-e_i$, with secondary fan $\Sigma_I$,
and define
\[
                  r_I(h)_{ij}=h_{I-i+j}-h_I .
\]
This is well defined modulo potentials $p_j-p_i$. Write $r=(r_I)_I$.
For a set $S$ of size $n-2$ and four further labels $a,b,c,d$
write
\begin{equation}\label{oct}
 h_{Sab}+h_{Scd},\quad h_{Sac}+h_{Sbd},\quad h_{Sad}+h_{Sbc}
\end{equation}
using $+\infty$ on nonbases. The local Dressian consists of heights
for which every finite minimum occurs at least twice. Let $H$ be the
linear space satisfying just the forced ties in \eqref{oct} with
exactly two finite sums. Use the integer lattices induced by integral
arrays throughout.

\begin{theorem}[Simultaneous pivot data]\label{recovery}
On the local Dressian, two heights give the same matroid subdivision
if and only if all the $r_I$ give the same respective subdivisions.
For each relatively open Dressian cone $\sigma^\circ$ and $h$ in it,
let $\tau^\circ$ be the relatively open product cone containing $r(h)$.
Then
\[
 H\cap r^{-1}(\tau^\circ)=\sigma^\circ,\qquad
 H\cap r^{-1}(\operatorname{span}\tau)=\operatorname{span}\sigma.
\]
The map $r$ on the lattice in $H$ is injective with saturated image.
\end{theorem}

\begin{proof}
On a matroid subdivision every cell containing $\one_I$ has only
single exchanges as edge directions there. Its tangent cone is
therefore generated by some of the original neighbour directions.
A supporting plane at $\one_I$ gives the inequalities for a lower
face of $r_I(h)$ with equality on these generators. Intersecting
the tangent cones with $\sum_{j\notin I}x_j=1$ in direction space
covers the vertex figure. This gives exactly the lower subdivision
of that figure. Thus the global subdivision determines the local
ones.

When all three sums in \eqref{oct} are finite, at pivot $Sad$ the
four exchanges of $a,d$ against $b,c$ form a square face. Its two
diagonal costs are the first two sums minus $2h_{Sad}$. The face
records their comparison, including equality. Other pivots
recover the other comparisons. The forced ties are already imposed
in $H$, and a matroid never has just one finite sum. Consequently
the same product cone forces membership in the Dressian and the
same tropical Pl\"ucker type. The result of \cite{OPS} quoted above
gives the same global cone. This proves the first equality.
Perturbing $h$ slightly in both directions inside the indicated
linear spaces gives the second equality.

We give the integrality argument over an arbitrary abelian group
written additively. Suppose the forced equalities hold and all
$r_I(h)$ are potentials. At a given $I$ choose one potential $p$.
It remains valid at each $J=I-a+b$. For a neighbour $K=J-i+j$
with $i=b$ or $j=a$, the basis $K$ equals $I$ or is its neighbour,
so the claim follows by subtraction. Otherwise put $U=I-i+j$.
If $U$ is a basis, the relation
$h_I+h_K=h_J+h_U$ follows from the forced equality or, in the
six-basis case, from a square at a pivot in the third pair.
This proves $h_K-h_J=p_j-p_i$. If $U$ is absent, the two bases
$I-a+j$ and $I-i+b$ must exist and the forced tie gives
\[
 h_K+h_I=h_{I-a+j}+h_{I-i+b}.
\]
Subtract the known difference $h_J-h_I$ to obtain the same
conclusion. Connectivity of the basis graph propagates the
original $p$ throughout. Thus $h$ is affine. This proves
injectivity over the reals. If all local classes are integral,
apply the argument modulo $\ZZ$ to the real heights. Lift the
resulting constant and potentials to the reals and subtract.
The new global representative is integral, proving saturation.
\end{proof}

\begin{corollary}[Normalized closures]\label{closure}
Assume $M$ realizable over $\CC$. In the torus of nonzero basis
coordinates modulo rescaling and column potentials take any
irreducible subvariety $V$ of the realization locus. Its closure
in the normal toric variety of the secondary fan of $P_M$ and the
closure of its simultaneous pivot image in the product of the
normal toric varieties of the $\Sigma_I$ have isomorphic
normalizations.
\end{corollary}
\begin{proof}
The pivot torus maps use ratios of minors, with harmless fixed
signs. The first closure is proper since the secondary fan is
complete. It meets only orbits of the Dressian subfan. Indeed a
curve from the dense locus to a boundary point gives a valuation in
the relative interior of its orbit cone. Such a curve can be obtained
by cutting through the point and normalizing a branch. Lift the
generic torus coordinate to the Pl\"ucker torus using a splitting
of the torus quotient. The Pl\"ucker relations imply the minimum
condition. Thus the fan map of Theorem~\ref{recovery} induces a
proper morphism of closures onto the second one.

The forced two-term relations on the realization locus fix the
corresponding characters up to prescribed signs. By irreducibility
$V$ lies in a translate of the connected subtorus with cocharacter
space $H$. On the orbit of $\sigma$ its closure lies in the orbit
of this same translated subtorus through the distinguished point
of $\sigma$ (translate the entire orbit by the fixed translation).
Indeed the closure of the subtorus is the toric image from the
fan intersected with $H$, a proper map by completeness, and
$\sigma\subset H$. The linear map of the resulting orbit tori is
\[
 H/\operatorname{span}\sigma\ \longrightarrow\
             \left(\bigoplus_I\operatorname{span}(\Sigma_I)\right)/
                         \operatorname{span}\tau ,
\]
where the quotient on the right is taken after the direct sum.
Its kernel is zero by Theorem~\ref{recovery}, so the torus kernel
is finite. There are finitely many orbits. Hence the map is
proper and quasi-finite, thus finite. On the original translated
torus it is an embedding by saturation, so it is birational.
Normalization now gives the assertion.
\end{proof}

\paragraph{How many pivots?}
For detecting the subdivision it is enough that every six-basis
octahedron has selected pivots from two different opposite pairs.
Indeed two comparisons involving one common sum determine the
tropical type under the minimum condition. The Catalan cover
itself fails to detect even all realizable subdivisions for
$n=k\ge3$. Take $J$ to be the last $n$ labels. Raise $h_J$ from
zero to one, keeping all other heights zero. This satisfies the
minimum condition and changes a square comparison at a neighbour
of $J$. Each standard first column in Section~\ref{git} contains
at least $\lceil n/2\rceil$ of the first $n$ labels, so neither it
nor any of its neighbours equals $J$. All its data remain zero.
For realizability choose the columns of $J$ generically in a
hyperplane with every $n-1$ independent and all remaining columns
generic. Every other maximal minor is nonzero. Move one column of
$J$ transversely to first order. This realizes the claimed heights.
The distinction explains why a cover of a weighted GIT space does
not by itself furnish a secondary compactification.

\subsection{The corners above occur on the global closure}
Let $M$ be uniform and $V$ the full realization locus in
Corollary~\ref{closure}. Let $X$ be its closure in the normal
secondary toric variety of the hypersimplex, and $Y_I^{\mathrm{sec}}$ the normal
secondary toric variety of the product of simplices at $I$.
These spaces are separate from the original weighted GIT charts.

\begin{proposition}\label{cornerlift}
The projection $X\to Y_I^{\mathrm{sec}}$ is an isomorphism over a Zariski
neighbourhood of each torus fixed point of $Y_I^{\mathrm{sec}}$. Consequently
the smooth local refinements used in Section~\ref{corners}
can be made on these neighbourhoods of the global closure.
\end{proposition}
\begin{proof}
Use the cone $\kappa$ of the chosen regular triangulation.
In the pivot matrix $[I_n\mid Z]$ every basis minor has a unique
initial matching in the interior of $\kappa$, as proved in
Section~\ref{corners}. Divide it by that signed monomial.
The resulting function is a sum of the constant one and monomials
in the dual cone vanishing at the fixed point. Invert all these
functions on the affine toric chart to obtain an open $U$.

The vector of initial matching costs is the tropical minor map
of Herrmann, Joswig and Speyer \cite[Theorem~7 and Corollary~14]{HJS},
also related to the work of Rinc\'on \cite{Rin}. It maps $\kappa$
linearly into a single closed hypersimplex secondary cone.
For clarity, the lower envelope at $x$ is the minimum
transport cost with row totals $1-x_i$ on $I$ and column totals
$x_j$ off $I$. The feasible matrices with every row and column
total at most one form the convex hull of partial matchings by
total unimodularity. Thus this minimum is the convex envelope of
the vertex costs. Its regions are obtained by coning the lower
simplices of the product from the pivot and intersecting with the
hypersimplex: a lower simplex supports exactly the transports
minimizing there, by linear programming duality. This proves the
needed cone statement directly.

Every regular character of the corresponding global affine
toric chart now pulls back to a regular monomial on the local
chart times a product of the inverted units with integer powers.
The monomial is regular by the cone statement. The expressions
descend because rescaling a row or column acts on all terms of
each determinant with the same weight. They define a morphism
$U\to X$ by density of configurations with nonzero minors.
It is inverse to the projection over $U$: the two compositions
are identities on dense opens and both varieties are separated.
\end{proof}

This argument locates the matching corners on an actual compact
parameter space. It does not assert that these neighbourhoods
cover that space. A tropical linear space need not be induced by
a single pivot as in \cite[Example~11]{HJS}. The successive
operations in the argument are summarized below.
\begin{center}
\begin{tikzpicture}[node distance=12mm and 9mm]
\node[base] (a) {Configuration with all minors nonzero};
\node[base,right=of a] (b) {Global secondary closure $X$};
\node[base,right=of b] (c) {All pivot closures\\joint normalization};
\node[base,below=of a] (d) {Matrix torus\\at one pivot $I$};
\node[base,below=of b] (e) {Secondary variety $Y_I^{\mathrm{sec}}$\\of the product};
\node[base,below=of c] (f) {Smooth local refinement\\matching test};
\draw[arr] (a)--(b);
\draw[arr] (a)--(d);
\draw[arr] (b)--node[above,font=\scriptsize]{$\sim$}(c);
\draw[arr] (b)--node[right,font=\scriptsize]{$r_I$}(e);
\draw[arr] (d)--(e);
\draw[arr] (f)--(e);
\end{tikzpicture}
\end{center}
The left square commutes on the configuration locus. The top
right comparison means the isomorphism after normalization in
Corollary~\ref{closure}. The bottom right arrow maps a refined
neighbourhood to the open of Proposition~\ref{cornerlift}.

\subsection{From logarithms to polytropes and a labelled count}
The polytope $P(c)$ in \eqref{growth} is an alcoved polytope of
type $A$, also called a polytrope. We use its labelled normal fan.
For the underlying combinatorics and volume polynomials see
Tran \cite{Tran}, Joswig and Schr\"oter \cite{JS} and
Brandenburg, Elia and Zhang \cite{BEZ}. The same object thus
governs the leading period and the triangulations needed to decide
uniqueness of the logarithm-free line.

Let $B_n$ be the convex hull of the roots $e_j-e_i$, $j\ne i$,
and let $a_n$ count coherent triangulations of its boundary
using all the given vertices with their labels. Here coherent
means that one choice of heights on the roots gives the prescribed
lower triangulation on each facet. Let a \emph{matching point}
of $X$ mean the lift in Proposition~\ref{cornerlift} of a torus
fixed point satisfying Theorem~\ref{matching} at half exponents,
for at least one pivot. We count points before introducing any
smooth refinements.

\begin{theorem}\label{countmatches}
For $2n$ labelled hyperplanes the number of matching points of
$X$ is
\[
                    \frac{(2n)!}{2^n n!}\,a_n .
\]
Above each pairing of labels there are exactly $a_n$ such points.
In particular for $n=2,3,4$ the numbers are $3,15,6510$ respectively.
\end{theorem}
\begin{proof}
\emph{Fixed pivot and matching.}
Order the pairs and normalize the matched entries to one.
Contracting the matching of a lower spanning tree gives an oriented
tree on the $n$ pairs. A supporting plane of the product is given
by potentials $u_i+v_j\le c_{ij}$ with equality along the tree.
The matching forces $u_i=-v_i$, so these are exactly the
inequalities of $P(c)$. Consequently the possible contracted trees
record all the vertices of $P(c)$ by their active inequalities.

No contracted tree has a two-step directed path by the strict
triangle inequalities. Hence its edges run from one set of sources
$S$ to the complementary sinks $S^c$. The corresponding roots lie
in a single facet of $B_n$, exposed by the functional with values
zero on $S$ and one on $S^c$. Every facet arises in this way:
roots maximizing any nonconstant functional run from its minima
to its maxima, and a facet requires all indices. This facet is a
product $\Delta_{|S|-1}\times\Delta_{|S^c|-1}$. The triangulation
induced there by the costs is also the restriction of the product
triangulation to the face of entries $S\times S^c$. Every maximal
simplex on that face has $n-1$ entries. It extends to a product
tree, which already contains $n$ matched entries. Conversely each
contracted tree gives just such a simplex. Thus these boundary
triangulations determine and are determined by the product
triangulation. Conversely any coherent family is realized by
off-diagonal costs $1+\epsilon h_{ij}$ with $h$ inducing the family
and $\epsilon>0$ sufficiently small. A further generic perturbation
preserves the facet triangulations and the strict triangle tests.
This proves the count $a_n$ at a fixed matching.

\emph{Identifications between pivots.}
Switch the pivot label and nonpivot label in one pair $h$.
Take a monomial arc of generic interior costs in the original
corner. With diagonal entries one, pivoting replaces the off-diagonal
entries away from pair $h$ by
\[
             Z_{ij}-Z_{ih}Z_{hj}\qquad(i,j\ne h,\ i\ne j).
\]
The entries incident to $h$ are unchanged up to signs, and the
other diagonal entries become $1-Z_{ih}Z_{hi}$. Strict triangle
and two-cycle inequalities imply that all normalized costs in the
new chart are unchanged. Its limit is therefore the corresponding
fixed point of the same labelled type. By the projection and
uniqueness in Proposition~\ref{cornerlift} the point of $X$ is
unchanged. Such switches connect all choices of one pivot label
from each pair. Reordering pairs only relabels the same construction.

Different pairings have different images in the balanced GIT
space. Indeed the rational map to this space is regular near
each matching point. On the open of Proposition~\ref{cornerlift}
the Birkhoff monomials of degree one are permutation terms.
After division by the minimal term each is regular, and all the
others vanish at the fixed point. Every equal integral margin
array is a sum of permutation matrices by the bipartite matching
theorem, so this gives a morphism to the transportation variety.
The normalized determinant is a unit there near the point. Thus
Lemma~\ref{chart} gives the GIT map, whose value is the configuration
of $n$ independent lines each repeated twice. Distinct pairings
are distinguished by a product $p_Ip_{I^c}$: choose a transversal
of one pairing containing both ends of a pair belonging only to
the other. This also proves that no further points are identified.
There are $(2n)!/(2^n n!)$ pairings.

\emph{Small dimensions.}
For $n=2,3$ every facet is a simplex. For $n=4$ only the six
square facets require choices. For $S=\{i,j\}$, $S^c=\{k,l\}$
in increasing order put
\[
              d_S=h_{ik}+h_{jl}-h_{il}-h_{jk}.
\]
The six signs specify all diagonals. In lexicographic order the
only linear relation is
$d_{12}-d_{13}+d_{14}+d_{23}-d_{24}+d_{34}=0$.
To check uniqueness compare coefficients of
$h_{14},h_{13},h_{24},h_{23},h_{32}$ successively in any relation.
They determine the coefficients of $d_{13},d_{14},d_{23},d_{24},d_{34}$
from that of $d_{12}$. Thus the image is the whole hyperplane.
It meets all open orthants except the two with every summand
of the relation of the same sign. This gives $a_4=2^6-2=62$
and $105\cdot62=6510$.
\end{proof}

In particular the count for eight planes describes points with
the specified local property on this particular labelled closure.
It is neither a count modulo permutations nor a count of all
limits on arbitrary resolutions.

\paragraph{An exact computation for ten hyperplanes.}
For $n\le5$ every facet of $B_n$ is a simplex or a product with
a segment. In a product $\Delta_1\times\Delta_r$ all circuits
are squares because the smaller part of its bipartite graph has
two vertices. The triangulation is determined by the signs of
the square comparisons: a proposed lower tree is checked by
adding each missing edge and testing its unique circuit.
Conversely each square diagonal is visible on a face. Thus $a_n$
is precisely the number of chambers in the arrangement of
$6\binom n4$ hyperplanes
\[
       h_{ik}+h_{jl}-h_{il}-h_{jk}=0,\qquad
          i<j,\quad k<l,\quad |\{i,j,k,l\}|=4 .
\]
The two pairs are ordered relative to each other. For $n\ge6$
larger circuits are possible and the reduction to squares is
no longer justified by this argument.

The following exact calculation supplements Theorem~\ref{countmatches}.
The orbit column divides out the simultaneous permutation action
on the $n$ pair labels by counting orbits. The last column keeps
the original $2n$ hyperplanes labelled.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$n$ & Squares & $a_n$ & Orbits & Pairings & Matching points\\
\midrule
2 & 0  & 1 & 1 & 3 & 3\\
3 & 0  & 1 & 1 & 15 & 15\\
4 & 6  & 62 & 6 & 105 & $6\,510$\\
5 & 30 & $3\,262\,698$ & $27\,248$ & 945 & $3\,083\,249\,610$\\
\bottomrule
\end{tabular}
\end{center}
In particular $27\,248$ is the known count up to $S_5$
\cite{Tran,BEZ}. Multiplication by $5!$ would give an incorrect
labelled count since some types have stabilizers.

Here are the details for reproducing the table without a
triangulation package. For distinct hyperplanes $H_1,\ldots,H_b$
the number of chambers is
\[
  1+\sum_{i=1}^b
       R\big(\{H_j\cap H_i: j<i\}\text{ in }H_i\big),
\]
where $R$ is the same count and $R(\varnothing)=1$.
Indeed the new hyperplane splits exactly the existing chambers
it meets in their interiors. Each such intersection is convex
and gives one region on the new hyperplane. To restrict the
earlier normal $v$ to a hyperplane of normal $u$, choose
$u_p\ne0$ and replace $v$ by $u_pv-v_pu$. Divide by its content,
normalize sign and remove duplicates. The file \texttt{regions.cpp}
runs this recursion in both insertion orders using signed integer
arithmetic. It computes the orbit column separately by averaging
fixed chamber counts over permutations. A fixed chamber meets
the fixed subspace by convex averaging. Conversely a fixed point
off the walls belongs to a unique invariant chamber. Thus one
identifies coordinates in each orbit of ordered pairs and repeats
the counts in the fixed subspace, returning zero if a wall
contains that subspace. The largest absolute normal entry before
rescaling in these runs was ten.

\section{Which slice arguments survive for sparse quivers?}\label{quiver}
A sparse matrix of coordinates cut out by additional determinant
equations need not be an affine quiver representation. We treat
independent arrow parameters, exactly the hypothesis used for the
cross arrows of \eqref{slice}. Let $Q$ be a finite strongly connected
directed multigraph without loops. Each arrow has weight head minus
tail. Take a generic integral character $\epsilon$ of total zero,
nonzero on each proper nonempty vertex set. Write $p$ for the
projective map from its stable quotient to the affine quotient.
The effective torus divides out common scalars.
When $Q$ has just one vertex both quotients are points and the
following assertions use the empty test.

\begin{theorem}\label{qsparse}
At the affine origin the natural zero-character operator restriction
is an isomorphism exactly when deletion of each single arrow leaves
a strongly connected graph.

For the smallness test take every partition into blocks inducing
strongly connected subgraphs, allowing singletons. Contract the blocks,
retaining all cross arrows, and sum $\epsilon$ on each block.
Write $s$ for the number of blocks and $N$ for the cross arrow count.
For each total order keep the $F$ forward arrows. Test every nonempty
proper set with no incoming retained arrow for a strictly negative
character sum. Among orders passing these tests, the exact smallness
condition, for all partitions with $s>1$, is
\[
                            2F-N<s-1 .
\]
For semismallness replace $<$ by $\le$.
\end{theorem}

\begin{proof}
The positive circulation obtained by summing simple cycles is
strictly positive on all arrows. Each coordinate is primitive on
the circulation lattice since there is a simple cycle through it.
If deletion preserves strong connectivity, the same construction
on the deletion makes each coordinate a distinct facet. The
falling factorial proof of Proposition~\ref{rad} applies unchanged.

Conversely let deletion of $e$ destroy strong connectivity.
The underlying undirected graph stays connected by the return path
around a cycle through $e$. Some remaining arrow $f$ therefore
joins distinct strong components, so every nonnegative circulation
vanishing at $e$ also vanishes at $f$. The $e$ inequality is
either redundant as a facet description or duplicates a primitive
facet form. For a simple cycle $C$ through $e$ consider the
Laurent operator with shift $-\one_C$ and coefficient
\[
              \prod_{\nu:\,\nu(\one_C)=1}\nu(\vartheta),
\]
over distinct primitive facet forms. All are coordinate
restrictions and take values zero or one on this cycle.
This operator preserves the circulation semigroup ring, since
any forbidden shift crosses a facet with initial value zero.
It is a differential operator there by restriction and the
iterated commutator definition. Upstairs a lift would require
every coordinate factor of $C$, counted with multiplicity.
A nonfacet factor is missing, or a repeated facet occurs only
once. In the latter case the duplicate arrow also lies on $C$
by equality of primitive forms. The divisibility fails in the
polynomial ring on the circulation space, also after clearing
a denominator nonzero at the origin, by taking its constant
shift component.

For the map $p$, connected stable supports admit tree gauges
and give a smooth quotient. The full torus is stable because a
strongly connected graph admits flows of any zero-sum divergence,
strictly positive after adding a circulation. Thus $p$ is
birational and surjective. An affine closed orbit is precisely
one whose support is a union of directed cycles: scale cross
arrows between its strong components to zero in topological
order, and on the remaining support a positive invariant monomial
keeps every nonzero coordinate invertible. Inverting these cycle
monomials and gauging a spanning tree in each component leaves
a smooth internal factor and the independent contracted arrows.
All their invariant cycles must vanish over the chosen orbit.
Every stated partition occurs by taking all internal arrows
nonzero. After the tree gauges, the contracted character is the
sum on each block because internal arrow weights telescope.
An allowed flow on contracted arrows lifts to a full flow:
the remaining divergence has zero sum in each block and can
be carried on its strongly connected internal support by paths
from supply to demand. The associated codimension is $N-s+1$ as in \eqref{cod}.
The stability inequalities are exactly the indicated cut tests:
a nonnegative flow supplies nonpositive divergence on each
no-incoming set. Conversely a separating functional for the cone
of feasible divergences is nondecreasing along arrows, hence
modulo constants a nonnegative combination of negatives of
indicators of no-incoming sets, which proves sufficiency.
Genericity makes the inequalities strict. Adding any missing
forward arrow preserves stability. Thus the dimension over this
stratum is $\max(F-s+1)$ by topological sorting and the residual
tree gauge. Comparing twice this dimension with codimension
gives the two criteria.
\end{proof}

On a directed three-cycle with multiplicity $b$ on each side a
stable acyclic support uses two sides. Indeed one side disconnects
and three give a cycle. Thus $F=2b$, $N=3b$, $s=3$ at the origin.
For $b\ge3$ no generic chamber is even semismall. The universally
small direction of Theorem~\ref{C} depends essentially on its
special multiplicities. Also, testing prefixes alone on a sparse
order can fail: in the order $1,2,3$ retain only $1\to3,2\to3$.
The character $(-2,1,1)$ passes the prefix tests but fails at
$\{2\}$. Adding both reverse arrows realizes this order in a
strongly connected quiver.

\section{Normal toric relations and refinements}\label{relations}

There is a useful extension beyond independent arrows. A normal
affine toric presentation admits binomial relations between its
monomials. The relevant data are the lattice and the facets of
its actual cone. Counting the variables of a chosen presentation
would give a nonintrinsic test. We derive the criterion from the
classical graded description of differential operators on semigroup
algebras \cite{Mus,MV,ST}. The category and the zero-character
convention are those of Section~\ref{radial}.

Let $M$ be a lattice and $C\subset M_\mathbb R$ a full-dimensional
rational polyhedral cone. Allow a space of units. A torus $T$
acts on $R=\CC[C\cap M]$ by a lattice weight map. Write
$M_0$ for its kernel, $C_0=C\cap(M_0)_\mathbb R$ and
\[
        M' = M_0\cap\operatorname{span}_\mathbb R C_0,\qquad
        R_0=R^T=\CC[C_0\cap M'] .
\]
Use the primitive inward integral facet forms $\nu$ of $C$
on $M$, and $\mu$ of $C_0$ on $M'$. Facet forms include the
lattice normalization.

\begin{theorem}[Exact restriction criterion]\label{facetmap}
The restriction $D(R)^T\to D(R_0)$ is surjective if and only if
the multiset of \emph{nonzero} restrictions $\nu|_{M'}$ consists
of precisely the $\mu$, each once. When $M'=M_0$, quotienting
the source by the vertical Euler operators gives an injection,
hence an isomorphism exactly under the same condition. In
particular if the interior of $C$ meets $(M_0)_\mathbb R$,
then $M'=M_0$ and no restriction is zero.
\end{theorem}
\begin{proof}
Write $\vartheta$ for the vector of logarithmic derivatives,
so a linear form $f(\vartheta)$ acts on $x^u$ by $f(u)$.
For $a\in M$ put
\[
        F_{C,a}(\vartheta)=
       \prod_{\nu}\ \prod_{j=0}^{-\nu(a)-1}(\nu(\vartheta)-j),
\]
using empty products for nonpositive upper lengths. We recall
the graded formula and its proof in the normal case.
The group generated by $C\cap M$ is $M$, by adding a large
multiple of an integral interior vector. Localizing at the
monomials embeds $D(R)$ into the operators on the torus, with
finite Laurent expansions in $x^a P(\vartheta)$. Each such
homogeneous piece preserves $R$ separately because different
shifts give different output monomials. Preservation requires
$P$ to vanish on each integral slice in $C$ of the form
$\nu(u)=j$, $0\le j<-\nu(a)$. Primitivity gives an integral
point at that level. Translate it far enough along a relative
interior lattice vector of the facet to satisfy the other
inequalities. Adding nonnegative combinations of a spanning
set of integral facet vectors gives a Zariski dense set in
the affine hyperplane. In dimension one the slice is a point
and the same statement holds. Thus every displayed linear
factor divides $P$, and they are pairwise nonassociate.
Conversely the product kills every forbidden shift. Restricting
a torus differential operator which preserves the ring gives
a differential operator by iterated commutators. This proves
\[
       D(R)_a=x^a F_{C,a}\,\CC[M_\CC],
\]
where the last factor denotes polynomial functions on the
complexified exponent space. This is the normal semigroup
specialization of the graded formula of \cite{ST}.

The invariant pieces have $a\in M_0$. If $a\notin M'$ the
restriction is zero since no two allowed invariant exponents
differ by $a$. For $a\in M'$ the image coefficient ideal is
generated by $F_{C,a}|_{M'_\CC}$, since polynomial functions
extend from a linear subspace. A form vanishing identically
on $M'$ contributes no factor because $\nu(a)=0$. In
particular the restricted product is always nonzero.
The target ideal is generated by $F_{C_0,a}$.

Every facet of $C_0$ comes from at least one of the nonzero
restricted inequalities. Indeed take a relative interior
point of the facet. Some nontrivial inequality is tight there,
so its restriction is $k\mu$ for a positive integer $k$.
The claimed multiset equality gives equality of the ideals in
every degree. Conversely choose $a=-u$ with $u$ integral in
the relative interior of $C_0$. Each nonzero restriction is
positive on $u$. The two degrees are respectively
$\sum_\nu\nu(u)$ and $\sum_\mu\mu(u)$.
Each facet contributes at least its primitive value upstairs.
Any repeated, imprimitive or nonfacet inequality strictly
increases the first degree and rules out equality. With no
nonzero restrictions both cones in the comparison on $M'$
have the empty test.

If $M'=M_0$, the kernel in each invariant degree is exactly
the free factor $x^aF_{C,a}$ times the ideal of $(M_0)_\CC$.
This ideal is generated by the linear vertical Euler forms,
which commute with invariant operators. This proves the
injection. An interior point of $C$ in the kernel has all
strict inequalities and an open neighbourhood in that subspace,
proving the last assertion.
\end{proof}

\paragraph{Tests of all three qualifications.}
For the quadric cone $\CC[s^2,st,t^2]$ the lattice consists
of pairs $(a,b)$ of equal parity and the two forms $a,b$ are
primitive. Give weight $a-b$. Both restrict to the same
primitive coordinate on the diagonal. The quotient is the
smooth affine line with coordinate $st$, yet its derivative
does not lift: the shift $(-1,-1)$ requires two copies of the
coordinate factor. For weights $(1,2,-2,-2)$ on four free
variables all four orthant inequalities give distinct facets
on the kernel. The first restricts to twice a primitive form,
since $u_1=2(u_3+u_4-u_2)$ there. This again prevents a lift.
Finally with weight $b$ on $\CC[s,t]$ the second coordinate
restricts to zero and every operator on $\CC[s]$ lifts. Dropping
zero restrictions matters at a boundary face. If both variables
have weight one, $M'=0$ and $M_0$ is a line. The diagonal torus
quotient is a point and Euler reduction still retains the
difference of the two logarithmic derivatives. Hence the
injection cannot be asserted in that generality.

\subsection{An orbit test for maps of fans}
Consider a proper toric map $p:X_{\Sigma'}\to X_\Sigma$ induced
by a lattice isomorphism after tensoring with $\bbQ$, with
$\Sigma'$ subdividing $\Sigma$ in the resulting common vector
space. This includes finite index changes of the lattice.
For each source cone $\tau$ write $s(\tau)$ for the smallest
target cone containing it. The following is the orbit dimension
calculation behind the fibre formulas of \cite{CLS,dCMM}.

\begin{proposition}\label{fanbound}
Over any point of $O(\sigma)$ the exact fibre dimension is
\[
      f_\sigma=\max_{s(\tau)=\sigma}
                  (\dim\sigma-\dim\tau).
\]
The map is semismall if and only if
$\dim s(\tau)\le2\dim\tau$ for every $\tau$. It is small in
the fibre-dimension sense if and only if the inequalities are
strict for $s(\tau)\ne0$.
\end{proposition}
\begin{proof}
A relative interior point of $\tau$ maps to the relative
interior of $s(\tau)$. On corresponding orbits the lattice
map modulo the two cone spans is surjective over $\bbQ$.
The torus morphism is therefore surjective over $\CC$ with
fibres finite unions of tori of the displayed dimension
difference. These locally closed pieces exhaust the fibre.
Their maximum dimension gives $f_\sigma$. Since $O(\sigma)$
has codimension $\dim\sigma$, the semismall test is
$2f_\sigma\le\dim\sigma$. For smallness one needs strict
inequality whenever $f_\sigma>0$. For $f_\sigma=0$ it already
holds except on the dense orbit. Substitution proves both tests.
\end{proof}

For example a new ray through the interior of a cone of
dimension $h\ge2$ gives a fibre of dimension at least $h-1$.
It obstructs semismallness when $h\ge3$, and already obstructs
smallness for $h=2$. Conversely checking only rays can miss
a higher-dimensional cone in a refinement. For example take
the five-dimensional cone over the four-dimensional cross polytope
$\operatorname{conv}(\pm e_1,\ldots,\pm e_4)$ placed at height one.
Triangulate along the diagonal $[-e_1,e_1]$, taking one sign from
each of $e_2,e_3,e_4$ as the remaining three vertices. Intersecting
with the eight sign regions on the last three coordinates gives
exactly these simplices. All rays are old, yet the two-cone over
the diagonal maps to the full five-cone and $5>2\cdot2$.

In the setting of
Theorem~\ref{facetmap}, a variation by a character admitting
an interior rational lift gives exactly such a toric subdivision
when $C$ meets the weight kernel in its interior. Indeed,
choose an integral lift $u$ after clearing denominators.
The semi-invariant graded ring has degree $j$ exponents
$ju+v$ with $v\in M_0$ and $ju+v\in C$. Its polyhedron in
the kernel is $(C-u)\cap(M_0)_\mathbb R$ with recession
cone $C_0$. It is full-dimensional by the interior lift.
The usual polyhedron construction of toric Proj \cite{CLS}
gives its normal fan with support $C_0^\vee$, subdividing the
affine fan. Thus the orbit test can be applied even in the
presence of normal toric relations. A positive-dimensional
generic fibre would instead preclude semismallness for a
dominant proper map.

\subsection{Weighted images of secondary corners}\label{weightimage}
The matching test depends on exponents. There is a separate
question about the quotient weight at which the same corner is
viewed. Here take the uniform realization space and the projection
of Proposition~\ref{cornerlift}. Use the transportation variety
$Y_I$ of Section~\ref{git} for a fixed weight $w$.

\begin{theorem}\label{wlookup}
At any unrefined pivot secondary fixed point the map from the
global closure to $M_w$ is regular on a neighbourhood. Its value
in the pivot chart is the toric fixed point given by the unique
minimum-cost transportation array with margins $1-w_i,w_j$,
using any interior cost of the secondary cone. Two corners
at this pivot have equal images exactly when the arrays agree.
For a matching corner this optimum is supported on the
matching precisely when $w_i+w_j=1$ on each matched pair.
\end{theorem}
\begin{proof}
Divide the margin vector by the common total. Feasible arrays
are convex decompositions of this point of the product of
simplices. Minimizers use the vertices of the lower face over
that point, which is a simplex in the triangulation. Thus the
array is unique and is unchanged throughout the cone interior.
After restoring the total call it $B$. The secondary cone is
contained in the closed normal cone at $B$ of the transportation
polytope, giving the local toric morphism to $Y_I$ and its
fixed point.

We check that the fixed point actually lies on the required
GIT open. Every row and column sum is strictly less than one.
Consequently $B$ is a rational convex combination of partial
permutation matrices with a positive coefficient on the empty
matching: scale $B$ up slightly, use integrality of the bipartite
partial matching polytope, and scale back. Each partial matching
used minimizes the cost on its own rows and columns. Replacing
it by a cheaper matching would contradict optimality of $B$.
Clear the denominators to obtain a product of corresponding
basis minors, using $p_I$ for the empty matching. Its
multidegree is the total degree times $w$ by the margin
equations. In its pivot expansion the monomial of the scaled
array $B$ is the unique cheapest term, with coefficient a sign,
since each individual minimum is unique in a triangulation.
Thus this section is nonzero at the toric fixed point.
Lemma~\ref{chart} applies. The resulting morphism agrees with
the original rational map by density and Proposition~\ref{cornerlift}.
The glued open embedding at a fixed pivot identifies images
exactly as asserted. For a common matching, feasibility of a
supported array is precisely the complementary weight condition.
When feasible it is optimal because the matching lies in a lower
simplex.
\end{proof}

For example, label the pairs of a matching and put
$0<\lambda_i<1$ as in Theorem~\ref{matching}. Let $m_a$ be
the multiplicity of exponent $a$. If $m_{1/2}$ is odd or
$m_a\ne m_{1-a}$ for some $a$, no complementary pairing exists.
Otherwise the number of distinct unrefined points of the
labelled secondary closure satisfying the single-line test is
\[
       a_n\,\frac{m_{1/2}!}
        {2^{m_{1/2}/2}(m_{1/2}/2)!}
                       \prod_{a<1/2}m_a! ,
\]
where the product uses the distinct exponents present below
one half. Indeed the half labels pair freely and for each
other pair of complementary values one chooses a bijection.
The pivot-switch argument of Theorem~\ref{countmatches} is
unchanged, since the underlying closure is independent of the
exponents. At $w=\lambda$ the images for each pairing collapse
to one split configuration. Different compatible pairings are
separated by a nonvanishing section containing the minor of a
transversal of one pairing which fails for the other, obtained
by the partial-matching argument above. For general $w$ the
transportation array test replaces this collapse criterion.

\begin{corollary}[A divisorial obstruction]\label{avoid}
On the uniform secondary closure $X$ of
Proposition~\ref{cornerlift} the configuration map extends to
a proper birational morphism $X\to M_w$. Fix a pivot, let
$r_i=1-w_i$ and $s_j=w_j$ denote the transportation margins,
and take any pair of positions $(i,j)$. For $n,k\ge2$ define
\[
 h_{ij}=
 \begin{cases}
  k-1 & r_i<s_j,\\
  n-1 & r_i>s_j,\\
  n+k-3 & r_i=s_j.
 \end{cases}
\]
If some $h_{ij}\ge2$ the morphism is not small, and if some
$h_{ij}\ge3$ it is not semismall. In particular it fails to
be semismall for every weight when $n,k\ge4$, and also for
six lines at equal weights. These failures concern the secondary
morphism, distinct from the nearby-weight map of Theorem~\ref{C}.
\end{corollary}
\begin{proof}
For the extension, consider the larger projective space of all
Pl\"ucker coordinates. Its torus quotient at $w$ has polytope
\[
 \left\{ (b_B):b_B\ge0,\quad
         \sum_B b_B=1,\quad\sum_B b_B\one_B=w\right\}.
\]
The inequalities $0<w_i<1$ ensure that $w$ is interior to
the hypersimplex, so a strictly positive vector exists in this
polytope. Its normal fan lives in the height space modulo
affine functions. Indeed after clearing denominators its
homogeneous semigroup is all the lattice solutions of the
margin constraints in the nonnegative orthant. Its degree-zero
difference lattice is the lattice of affine relations: add a
large integral multiple of a strictly positive rational solution
to express any relation as a difference in equal degrees.
A decomposition of minimum cost is supported on the cell
containing $w$ in relative interior in the lower subdivision.
More precisely, all minimizers are exactly the feasible arrays
supported on that cell, by equality in the supporting plane
inequality. Hence the secondary fan refines this normal fan.
The induced toric morphism restricts on $X$ to a map into
$M_w$ by density, since the Grassmannian quotient is a closed
subscheme of the projective quotient by exactness of weight
spaces. The map is proper and birational since it agrees with
the identity on the common open configuration quotient.

In the pivot product of simplices lower just the entry $(i,j)$
to cost $-1$, keeping the rest zero. This is a ray of its
secondary fan. In fact the two maximal lower cells are cones
from that entry over the face omitting row $i$ and the face
omitting column $j$, respectively. Equivalently the lower
envelope on normalized margins is $-\min(r_i,s_j)$, since
that much mass can always be assigned to the distinguished
entry. Heights inducing these cells are affine on each of the
two omitted-index faces. Their row and column potentials can
be made equal on the overlap by shifting one pair of potentials
by opposite constants. Thus modulo affine functions only the
distinguished height remains free, proving the ray assertion.

The target minimizing face has codimension $h_{ij}$ in the
transportation polytope. If $r_i<s_j$ the entire row is forced,
leaving strictly positive margins on an $(n-1)$ by $k$ array.
If $r_i>s_j$ transpose the argument. In case of equality both
row and column are forced, leaving an $(n-1)$ by $(k-1)$ array.
Subtract the respective dimensions from $(n-1)(k-1)$.
Thus the ray maps into the relative interior of a target cone
of dimension $h_{ij}$.

Choose a maximal secondary cone containing the ray. The open
at its fixed point from Proposition~\ref{cornerlift} and
Theorem~\ref{wlookup} meets the ray orbit in a dense open.
There the global morphism agrees with the transportation
morphism, since both agree on a dense configuration open.
By the orbit calculation in Proposition~\ref{fanbound}, over
a dense constructible subset of a stratum of codimension
$h_{ij}$ the fibres therefore have dimension at least
$h_{ij}-1$. Indeed an open part of the ray orbit still maps
dominantly to that target orbit by restriction of the surjective
torus map. Comparing twice this lower bound with the
codimension proves the obstruction.
\end{proof}

\section{Code and reproducibility}
The complete R10 archive, including the manuscript sources, code, input data and reference outputs, is deposited at \href{https://doi.org/10.5281/zenodo.25706167}{DOI 10.5281/zenodo.25706167}. The material for this study is in \path{Code/XIII/}. The principal entry points are \path{Code/XIII/atlas.py}, \path{Code/XIII/corners.py}, \path{Code/XIII/regions.cpp}, \path{Code/XIII/relations.py}, \path{Code/XIII/walls.py}. The archive README and \path{Code/check_R10.sh} describe the cross-paper checks. Finite computational checks do not by themselves prove the geometric or motivic assertions.

The script \texttt{atlas.py} uses exact integer and rational arithmetic
to check the cyclic pivot and chart changes, the standard-tableau
count, the signed cut bound and the fibre formula on small examples.
The separate script \texttt{walls.py} checks the six-line
Euler matrix, the arrow obstruction, the semismall bound and
the positive tree formula
against enumeration by supports. These are supplementary checks. The structural proofs use no finite search. The additional count for ten hyperplanes uses the exact finite recursion in Section~\ref{fans}.
Twisted descent, regular scalar normalization, and arbitrary
untwisted extensions at the boundary are separate issues.
The small resolutions here do not in general resolve the discriminant
of hyperplane configurations. Section~\ref{fans} constructs normalized secondary closures by
a separate argument. Section~\ref{corners} analyzes individual toric corners.
The script \texttt{relations.py} checks weighted face codimensions and the complementary pairing count. The script \texttt{corners.py} tests the circuit and matching criteria
and some of their limitations.

\section*{Preparation and review}
This private working manuscript and the computation were developed
with OpenAI assistance for independent review by the authors.
The comparison with prior work is provisional.

\end{document}